\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Prescribing distances on almost all row pairs of a Latin square},
pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\T}{\mathsf T}
\newcommand{\eps}{\varepsilon}
\newcommand{\W}{\mathcal W}
\newcommand{\sym}[2]{[ #1,#2 ]}
\newcommand{\pl}{\mathcal P}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\begin{document}
\title[Prescribing distances on almost all row pairs]{Prescribing distances on almost all row pairs of a Latin square}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\begin{abstract}
The distance between rows of a Latin square is the sum of the
ordinary distances between the columns of each symbol. For every
sufficiently large order $n$ and every even integer within $n$
of $n(n+1)/3$, we construct a square in which all but
$O(n(\log n)^C)$ unordered pairs have that exact distance.
This includes either distance in the equality criterion for the
imbalance bound of Xia, Gomes, Selman and Szeider at orders
congruent to one modulo three. More generally, one can prescribe
distances independently between small groups of rows under a
bound on each group's sum of absolute deviations from the mean.
The construction realizes a
prescribed sum of distances of permutations, keeping exact
rank counts. Groups of rows can exchange members, which allows
the construction to accommodate a remainder at arbitrary orders.
The exceptional pairs can have large errors, and the attainment
problem remains open.
\end{abstract}
\maketitle

\section{The problem and result}

For a Latin square of order $n$ let $P(i,s)$ be the column of
symbol $s$ in row $i$, using ranks $0,\ldots,n-1$. Set
\[
 D(i,j)=\sum_s |P(i,s)-P(j,s)|,\qquad
 \mu=n(n+1)/3,\qquad I=\sum_{i<j}|D(i,j)-\mu|.
\]
The distances use the line, including at its two ends. The
table $P$ is Latin. Inverting the permutation in each row of
any Latin table of ranks gives a square with that position table.

\begin{theorem}\label{t:main}
There is an absolute $C$ such that for all sufficiently large
$n$ and every even integer $d$ with $|d-\mu|\le n$, there is a
Latin square of order $n$ with
\[
 \#\{\{i,j\}:i<j,\ D(i,j)\ne d\}
       \le n(\log n)^C.
\]
\end{theorem}

The choice of square may depend on $d$. If $n=3k+1$, either
$d=a=3k(k+1)$ or $d=a+2$ is allowed. These two numbers occur in
the question of Xia, Gomes, Selman and Szeider
\cite[Theorems 3 and 6]{Xia} on attainment of $I=4n(n-1)/9$.
See also \cite{LTS,RR,Trl,AH}. We recall why they are necessary
and sufficient. Every $D$ is even by summing signed differences,
and $\sum_j D(i,j)=\sum_{u,v=0}^{n-1}|u-v|=(n-1)\mu$.
For $D=a+2x$ the supporting line $|6x-2|\ge2+2x$ is tight
on integers precisely at $0,1$. Sum over pairs, using
$\sum x=\binom n2/3$, and divide by three. Thus equality holds
exactly for the two-distance condition, with $k$ upper partners
at each row. This also covers the empty pair set at $n=1$.
For $n>1$ in the eligible residue class no row can have
one constant distance to all the others, since its mean
$\mu$ is nonintegral. Thus any prescription of a \emph{single}
distance has at least $n/2$ exceptions. Theorem~\ref{t:main}
comes within a power of a logarithm of this necessary count.

Theorem~\ref{t:free} allows independent prescriptions on
pairs of small bundles of rows. In particular, we can match
a distance matrix with the exact degree pattern of an
attaining square, with the same order of magnitude for
the number of exceptions. See Corollary~\ref{c:regular}.
The companion paper \cite{Intervals} uses groups of size
$\asymp\sqrt n$ and a bounded degree graph of exceptions on
the groups. It also treats cyclic squares. Here we need
much smaller groups and give a self-contained proof for
arbitrary orders.

Our bound concerns the number of pairs. For the squares
constructed here the sum $I$ is large. Most rows are in bundles
of size $n^{o(1)}$ and different rows in the same bundle
usually receive ranks in the same short interval. Hence
Theorem~\ref{t:main} does not establish attainment or give
a small value of $I$.

\subsection{Plan of the proof}
We write $n=tm+r$. Both $m$ and $r$ are of size at most a fixed power of $\log t$.
There will be $t$ slots of $m$ consecutive ranks and a last
slot of size $r$. Almost all symbols use a permutation of
the first $t$ slots on $t$ bundles of rows. We group symbols
into classes, using balanced sets of ranks to make the
distances between different slots depend only on their centers.

There are three problems with this outline.
\begin{enumerate}
\item We need exact distances for quadratically many pairs of
bundles. The list of permutations has prescribed assignment
counts and length only slightly greater than linear in $t$.
We prove a correction result for such lists. It uses changes
at decreasing scales, first controlling operator norm and
then individual entries. The choices within one pair of
permutations interact. Bounding this interaction is the main
reason for the constrained sign estimate in Section~\ref{s:frame}.
\item The remainder requires some rows in each bundle to
visit the last slot. Their contributions are different. To
compensate, on some of the permutations we change the division
of the rows into bundles. A small family of such divisions
suffices. We also need exchanges of individual ranks to
control divisibility.
\item The desired change in the common distance has the same
sign on many pairs. Its row sums would be too large. We
leave out a sparse graph of pairs and use its edges to
restore the row sums while keeping the operator norm small.
\end{enumerate}

We give the auxiliary estimates first, then the construction
in Sections~\ref{s:parameters}--\ref{s:finish}. Unless indicated
otherwise all implicit constants are absolute. We use $L=\log t$
and write $\pl$ in upper bounds for a factor at most $C L^C$,
with $C$ allowed to change from one occurrence to the next.
All recursions affecting these factors are evaluated explicitly.
The norm of a matrix is its Euclidean operator norm. We use
$\|\cdot\|_F$ and $\|\cdot\|_*$ for the Frobenius and nuclear
norms. Put
\[
 \W_v=\{F\in\R^{v\times v}: F=F^\T,\ F\one=0,\ F_{ii}=0\},
 \qquad \sym{x}{y}=xy^\T+yx^\T .
\]
For disjoint ordered pairs $ab,cd$ write
$R_{ab;cd}=\sym{e_a-e_b}{e_c-e_d}$. These rectangles
belong to $\W_v$.

\section{Integer matrices and assignment counts}\label{s:counts}

\subsection{Elementary estimates}
All auxiliary dimensions denoted by $v$ are comparable to $t$.
Here are the probability estimates we will use. For a sum of
independent centered variables bounded by $a_j$ in magnitude,
the exponential moment at $\lambda$ is at most
$\exp(\lambda^2\sum_j a_j^2/2)$. Apply convexity on
$[-a_j,a_j]$ and use $\cosh x\le e^{x^2/2}$. Conditional
versions give the same bound for martingale differences.
In particular, if changing independent input $j$ changes a
function by at most $a_j$, reveal the inputs successively
and apply the estimate to the conditional expectations.
We say that a centered variable is subgaussian with parameter
$A$ if it has such an exponential bound with
$\sum a_j^2$ replaced by $A^2$, allowing an absolute factor.
The tail at $x$ is then $2\exp(-\Omega(x^2/A^2))$.
If $\E\exp(c|Z|)\le C$ then the exponential moment of
$Z-\E Z$ is bounded by $\exp(C'\lambda^2)$ at sufficiently
small $|\lambda|$, by the Taylor series. Consequently a sum of
$N$ independent such centered variables has tail at most
$2\exp(-c'\min(x^2/N,x))$. In particular we can apply
this to squares of subgaussians of bounded parameter.

For a uniform permutation of a bounded list, any linear form
with coefficient vector $u$, after centering, is subgaussian
with parameter $O(\|u\|_2)$. Reveal the entries in decreasing
order of absolute coefficients. By coupling two next choices
with a transposition, the change in conditional expectation
is $O(|u_j|)$ at step $j$ in this order. The same proof
applies to permuting bounded vectors of bounded dimension
and using a vector coefficient at each position.

We use $\eps$-nets of the unit sphere in dimension $v$ of
size at most $(1+2/\eps)^v$, by taking disjoint balls of
radius $\eps/2$ at a maximal separated set. A bound on the
absolute quadratic form of a symmetric matrix on a $1/4$-net
bounds its norm up to a factor two, by expanding the difference
of two quadratic forms. The same holds for a rectangular
matrix tested on two nets by bilinear forms.

We will also use a rough estimate for independent centered
matrices of norm at most $B$, of dimensions at most $O(t)$.
Their sum over $M$ indices has norm $O(B\sqrt M\,L^2)$
except with probability $\exp(-\Omega(L^2))$.
Use symmetric matrices, by putting a rectangular matrix and
its transpose in opposite off-diagonal blocks. In the expected
trace of the $2p$th power, a word with a singleton index
vanishes. The remaining words number at most
$(p+1)M^p p^{2p}$ and each trace has magnitude $O(t B^{2p})$.
Take $p=\lceil L^2\rceil$ and use Markov's inequality.

\subsection{A graph on the labels}
Use the cube of dimension $a=\lceil\log_2 v\rceil$ with edges
between words differing at one bit. Map its vertices onto $v$
labels with fibers of size one or two, retaining parallel edges
and dropping loops. Denote the graph by $G_v$. Choose a
representative of each vertex. Routing from one representative
to another by changing the bits in order gives paths, or
walks, of length at most $a$, and each edge is used at most
$O(v)$ times over all ordered pairs. Indeed for a specified
step the destination bits before that step and the source bits
after it are fixed. In particular, by summing along paths,
\begin{equation}\label{e:exp}
 \sum_{ij\in E(G_v)} |y_i-y_j|\gg\sum_i |y_i-\overline y|.
\end{equation}
The graph has degree $O(L)$. Its edges can be divided into
$O(L)$ matchings by greedy coloring.

\begin{lemma}\label{l:cube}
Let $B$ be the incidence matrix of the oriented edges of $G_v$,
with columns $e_i-e_j$. For any integral $v$ by $v$ matrix $X$
with zero row and column sums there is an integral $Z$ with
\[
  X=B Z B^\T,\qquad
  \max |Z_{ij}|\le\pl(1+\max |X_{ij}|),\qquad
  \|Z\|\le\pl(\sqrt t+\|X\|).
\]
\end{lemma}

\begin{proof}
First solve on the left, allowing $O(tL)$ columns. Embed the
rows into the cube by putting each at its representative,
with zero rows elsewhere. For the moment let $B$ be the full
cube incidence matrix. There is a real solution $B Y=X$
on the cube by averaging each column over successive bits.
At a step send half the difference along each edge of that
bit, in the appropriate direction. The terminal column
is zero. These linear maps have Euclidean norms at most
one per step since the averaging is orthogonal projection.
Thus $\|Y\|\le\sqrt a\|X\|$ and the entry bound is at most
$\max |X_{ij}|$. Each row of $Y$ sums to zero.

An integral solution $Y_0$ linear in $X$ is given by routing
on a fixed spanning tree. The columns of $Y-Y_0$ are real
linear combinations of the oriented square faces, viewed as
cycles. Indeed the cycles of any graph are spanned by the
cycles obtained by adding a single edge to a spanning tree,
by clearing all edges outside the tree. A closed walk on the
cube can be reduced by commuting successive changes of
different bits and canceling consecutive changes of the same
bit. Commutation adds or subtracts one face. Choose a linear
right inverse for this representation on the cycle space.
The resulting coefficient matrix has a row per face, with
row sums zero.

Round each coefficient row to integers, preserving zero sum,
with error at most one per entry and a subgaussian error of
bounded parameter on each unit linear form. To see this,
first take dyadic entries. At the last binary place $2^{-h}$
the odd numerators occur in pairs. Add and subtract $2^{-h}$
within each pair using an independent fair sign, then continue
towards integers. Rounding of a coordinate stays between its
original floor and ceiling. The conditional exponential bounds
use squared coefficients totaling at most $2\cdot 4^{-h}$
at a step. Approximation within the zero-sum hyperplane,
keeping integer entries unchanged, and a subsequence of the
finite rounding laws give the general assertion.

Use independent choices on different rows. The coefficient
error has norm $O(\sqrt t\,\pl)$ for some realization by
the two-net bound, since there are $O(tL^2)$ faces.
The face-to-edge matrix has four entries of magnitude one
per column and at most $a$ per row. Its norm is at most
$2\sqrt a$ by Cauchy--Schwarz. Add the rounded combination to
$Y_0$. This proves the two required bounds for a one-sided
solution, with zero row sums and the same divergence.
Mapping back to the original labels just drops loops, with
the corresponding rows of the solution. Apply the construction
again to the transpose of this solution and transpose back.
In this second application the input has zero column sums,
which suffices for the averaging and tree routing. Its row
sums need not vanish. No row sums need be preserved on this
pass, so round the face coefficients independently to their
floors or ceilings preserving their means. The same entry and
subgaussian estimates hold and the divergence is unchanged.
\end{proof}

\subsection{Permuting pairs of slots}
A prefix of ordered slots means an initial segment, possibly
empty. For a list of permutations write its prefix matrix at
a prefix $S$ for the zero-one matrix on labels and permutations
with entries $\one_{\{f(i)\in S\}}$. Projection on the left
by $P_v=\id-\one\one^\T/v$ centers the columns.

\begin{lemma}\label{l:repair}
Suppose $v$ is even. Let $X$ be an integral matrix of size $v$
with zero margins and
\[
 \max |X_{ij}|\le D,\qquad \|X\|\le\sqrt t D,\qquad 1\le D\le t^2 .
\]
Using a number of layers bounded by $D\pl$, one can realize
assignment counts equal to the number of layers at every cell
plus $X$. Each layer consists of $v/2$ pairs of permutations
and has every centered prefix matrix of norm at most
$\sqrt t\,\pl$. The number of layers can be fixed in advance
from $v,D$, and increased arbitrarily.
\end{lemma}

\begin{proof}
Use Lemma~\ref{l:cube} and divide the cube edges into matchings.
Treat one ordered pair of matchings at a time, completing
each to a perfect matching and using zero coefficients at
the added edges. Let $h=v/2$ and write $Z'$ for the block of
coefficients on the two matchings. Choose
$K=\lceil D\pl\rceil$ large enough to have
$\max |Z'_{ij}|\le K$ and $\|Z'\|\le K\sqrt t$. The bounds
are uniform and we take $K$ polynomial in $t$.

In a layer use the addition table of $\Z/h\Z$ with random
independent labelings of the rows and the entries, as the
assignment of the $h$ label pairs to the $h$ slot pairs in
each of $h$ columns. A column gives two permutations. In the
cell $(i,j)$ referring to a label pair and a slot pair,
the two orders can be opposite, for a total of one at
each of the four positions, or equal, giving a change of
either sign times the two by two matrix with diagonal $1$
and off-diagonal $-1$. Across $K$ layers use equal orders
on a uniform subset of $|Z'_{ij}|$ layers with the required
sign. Use independent fair opposite orders elsewhere.
All cells are sampled independently. This realizes the
block contribution exactly.

Here are details of the norm bound. For a fixed prefix, in
each permutation first replace the two indicators on a label
pair by their average. In each half of the layer the resulting
matrix, centered, consists up to repetition and row order
of cyclic shifts of a uniformly permuted bounded centered
list. Its norm is $O(\sqrt{tL})$ with probability $1-O(t^{-10})$,
by the permutation estimate on the nonconstant Fourier sums.
Indeed the shifts are diagonalized, up to reflection, by
the orthonormal characters $h^{-1/2}\exp(2\pi\mathrm i kx/h)$,
and the norm is the largest unnormalized absolute Fourier sum.

For the difference within the pairs we must estimate matrices
of signs times fixed factors $d_j$ of magnitude at most one
depending only on the slot pair. Conditional on the addition
table, the fluctuations from their means in either half of
one layer are independent and bounded. Their norm is
$O(\sqrt t)$ with exponentially high probability by the net
bound. The means come from the matrix
\[
 A_{ij}=d_j Z'_{ij}/K,\qquad \|A\|\le\sqrt t.
\]
Its rows are subjected to a common uniform permutation and
then to distinct uniform cyclic shifts. The constant parts of
the rows have norm at most $\sqrt t$ as a matrix, since
taking row means is an orthogonal projection. The nonconstant
parts after the common permutation have all their unitary
Fourier coefficients $O(\sqrt L)$ except with probability
$O(t^{-10})$, by the same estimate as before.

To see that the distinct shifts suffice, consider the rows
in two halves of size at most $\lceil h/2\rceil$. For either
half in isolation reveal the shifts successively. Each next
centered row $y^\T$ satisfies $\|y\|_2^2\le R=4h$ and,
conditionally, $\E yy^\T\preceq C L\,\id$. Indeed the
conditional expectation is bounded by twice the average
over all shifts, which is diagonal in the Fourier basis
with the squared absolute Fourier coefficients on the diagonal.
For the sum $S$ of the preceding outer products,
\[
 \E\tr\exp((S+yy^\T)/R)
 \ \le\ (1+(e-1)CL/R)\tr\exp(S/R)
\]
conditionally. To check this, expand powers in the exponential.
A word with $k\ge1$ insertions of $yy^\T$ in a power of
degree $p$ has trace $\prod_{j=1}^k y^\T S^{a_j}y$ with
$\sum a_j=p-k$. This is at most
$R^{k-1}y^\T S^{p-k}y$, by the power mean inequality on the
spectral measure at $y$. Take conditional expectations and
sum the $\binom pk$ words. Iterating and using Markov's
inequality gives $\|S\|=O(tL)$ at the end of either half
with probability $1-O(t^{-10})$, increasing the constant
as needed.

For polynomially many layers these estimates give a joint
choice for all prefixes and both permutations of each column,
with arbitrary fixed polynomial savings by increasing the
constants. Finally a layer with zero changes is allowed.
\end{proof}

\section{Signed changes with overlapping intervals}\label{s:frame}

Let $v\asymp t$, $l=\lfloor v/32\rfloor$ and
$tL^{40}\le N\le t^2$. Independently at each $i\le N$ take
two matchings of $l$ ordered pairs each, assigning distinct
uniform labels to their combined $4l$ endpoints. Write $U_i,V_i$
for their incidence matrices. For each $i$ let $I_{ij}$,
$1\le j\le l$, be intervals of $s$ consecutive integer
cut positions in a line of length $O(t)$. These may depend
on the matchings. For a vector $x=(x_i)_{i=1}^N$ with
$x_i\in\R^l$ define the matrix $B(x)$ by its columns, indexed
by $i$ and cut position $h$,
\begin{equation}\label{e:B}
 B(x)_{i,h}=s^{-1/2} V_i D_{ih} x_i,\qquad
 D_{ih}=\diag(\one_{\{h\in I_{ij}\}})_{j=1}^l .
\end{equation}
The squared Frobenius norm is $2\sum_i\|x_i\|_2^2$.
Take independent fair sign vectors $\epsilon_i$ of length
$l$, after fixing the matchings and intervals.

\begin{lemma}\label{l:frame}
With probability $1-O(t^{-4})$, simultaneously for all
$F\in\W_v$,
\begin{equation}\label{e:frame}
 \max_{\max|x_{ij}|\le1,\ \|B(x)\|\le\sqrt N}
  \sum_i x_i^\T V_i^\T F U_i\epsilon_i
      \ \gg\ N\|F\|_*/L^5 .
\end{equation}
\end{lemma}

The second constraint will bound the interactions between
overlapping intervals. In the proof it is important that the
vectors on the left of a low-rank representation of its dual
variable are shared by all $i$.

\subsection{Compression and sign estimates}
Write $T_i(F)=V_i^\T F U_i$. We first show that with the
stated probability
\begin{equation}\label{e:compress}
 \sum_i\|T_i(F)\|_*\gg N\|F\|_* \qquad(F\in\W_v).
\end{equation}
Consider the self-adjoint map
\[
 \Phi_i(F)=\tfrac12(V_iV_i^\T F U_iU_i^\T
                         +U_iU_i^\T F V_iV_i^\T)
\]
on symmetric matrices, with the trace inner product. It maps
$\W_v$ into itself. There $\E\Phi_i=\gamma\id$ for
$\gamma=4l^2/(v(v-3))$. Indeed $\langle F,\Phi_i(F)\rangle
=\|T_i(F)\|_F^2$. For two distinct labels $a,b$ the difference
of their rows in $F$ sums to zero even after deleting these
two positions and loses squared norm $2F_{ab}^2$ on deletion.
Summing the squared differences of two remaining coordinates
over their ordered choices therefore gives $2(v-2)$ times
the remaining squared norm. Summing over $a,b$ gives
$4(v-2)(v-1)\|F\|_F^2$. Average, multiply by $l^2$ and polarize.

The empirical map $\Phi=N^{-1}\sum_i\Phi_i$ satisfies
\[
 \|(\Phi-\E\Phi)(F)\|\le (\gamma/2)\|F\|
\]
on all symmetric matrices at once, with failure probability
$\exp(-\Omega(N))$. In fact for unit $u$ each $\Phi_i(uu^\T)$
has nuclear norm at most four. The expected Frobenius norm
of $(\Phi-\E\Phi)(uu^\T)$ is $O(1/\sqrt N)$ by independence,
so the expected nuclear norm is $O(\sqrt{v/N})$. Changing
one matching input costs at most $8/N$ in nuclear norm.
Apply bounded differences and a $1/4$-net to get nuclear
norm at most $\gamma/4$ at its points. By self-adjointness
and the duality of nuclear and operator norms this gives
the assertion on passing from the net to the sphere.
The same duality bounds $\Phi-\E\Phi$ on symmetric matrices
in nuclear norm. Now $\|\Phi_i(F)\|_*\le2\|T_i(F)\|_*$
and $\|T_i(F)\|_*\le2\|F\|_*$ by the norms of the incidences.
This proves \eqref{e:compress}.

For a fixed orthogonal projection $Q$ of rank $k$ and
independent fair signs $\epsilon$ we will use
\begin{equation}\label{e:sb}
 \Pr(\|Q\epsilon\|_2^2<k/2)\le e^{-c k}
\end{equation}
for some $c>0$. To verify this, take a random subset $J$
selecting coordinates independently with probability $1/2$.
Then $\epsilon^\T Q\epsilon-k$ is the average over $J$ of
$4\epsilon_J^\T A\epsilon_{J^c}$ where $A=Q_{J,J^c}$.
Use Jensen on the exponential with parameter $\lambda$.
For fixed $J$, averaging first over the signs on $J$ gives
the exponential moment bound
$\E\exp(8\lambda^2\|A\epsilon_{J^c}\|_2^2)$. Introduce
an independent standard Gaussian vector $g$ to write this
as $\E\exp(4\lambda g^\T A\epsilon_{J^c})$. Another sign
bound gives at most
$\E\exp(8\lambda^2\|A^\T g\|_2^2)\le\exp(C\lambda^2 k)$
for $|\lambda|\le1/8$, by the Gaussian square moment in
a singular basis, since $\|A\|\le1$ and $\|A\|_F^2\le k$.
Taking a sufficiently small fixed negative $\lambda$
proves \eqref{e:sb}.

\subsection{Uniform distance from short spans}
Condition on the matchings and intervals with
\eqref{e:compress}. We use $k$ ranging over powers of two
up to $l$. Put $u=\lfloor k/L^2\rfloor$. For any list
$\mathcal Y$ of at most $u$ unit vectors of $\R^v$ form,
for each $i$, a dictionary consisting of the standard
basis of $\R^l$ and the nonzero vectors
\[
 D_{ih}V_i^\T y,\qquad y\in\mathcal Y,
\]
normalized to unit length. We only need $\mathcal Y$ drawn
from a fixed $t^{-8}$-net of the unit sphere.

We claim that with failure probability $O(t^{-5})$, for every
$F\in\W_v$ with $\|F\|_*=1$ there is a $k$ such that for
\emph{every} such list, at $\gg N/L$ indices $i$ the vector
$T_i(F)\epsilon_i$ has Euclidean distance
\begin{equation}\label{e:dist}
   \gg 1/(\sqrt k L)
\end{equation}
from all spans of at most $u$ dictionary vectors at that
index. The set of indices can depend on the list.

For each $i$ group the singular values of $T_i(F)$ by
index from $k$ through $2k-1$, stopping at the last one.
Writing $s_k$ for the $k$th largest singular value, each
group has sum at most $k s_k\le2$. By \eqref{e:compress}
some $k$ satisfies
\[
 s_k(T_i(F))\ge 2c_1/(kL)
\]
on at least $c_2 N/L$ indices for fixed small $c_1,c_2>0$.
Replace $F$ by a net point $F'$ obtained by retaining its
largest $\lceil k L^{16}\rceil$ absolute eigenvalues, or all
if fewer, and approximating these eigenvalues and their unit
eigenvectors to $t^{-8}$. There are
$\exp(O(t k L^{17}))$ points. By the unit sum of absolute
eigenvalues,
\[
 \|F-F'\|\le 1/(kL^{16})+O(t^{-6}),\qquad
 \|F-F'\|_F\ll 1/(\sqrt k L^8).
\]
In particular $s_k(T_i(F'))\ge c_1/(kL)$ on the indicated
indices.

For each fixed $F'$ having this last property on at least
$c_2 N/L$ indices, and a fixed dictionary list, project
$T_i(F')$ off any one of the candidate spans. At least
$k-u$ singular values still meet the threshold by intersecting
the first $k$ right singular directions with the kernel
of the map into the span. By \eqref{e:sb} the projected sign
image has norm at least $c_3/(\sqrt k L)$ except with
probability $e^{-c_4 k}$. The number of spans for one index
is $\exp(O(u L))$. This still gives a failure probability
at most $e^{-c_5 k}$ for that index at large $t$.
A fixed positive fraction of the indicated indices therefore
satisfy the simultaneous bound except with probability
$\exp(-\Omega(kN/L))$. For large $k$ use a union bound
on the choice of half the indices as failures, and for
bounded $k$ use the positive success probability and bounded
differences. This permits a union bound over all $k,F'$ and
the $\exp(O(t u L))$ dictionary lists.

Finally, with failure probability $\exp(-\Omega(N))$,
\begin{equation}\label{e:outer}
 \left\|\sum_i (U_i\epsilon_i)(U_i\epsilon_i)^\T\right\|\ll N .
\end{equation}
Indeed the independent projections onto a unit vector are
subgaussian with bounded parameter, so apply the estimate
for squares and a net. Consequently, simultaneously for
every matrix $A$,
\[
 \sum_i\|T_i(A)\epsilon_i\|_2^2\ll N\|A\|_F^2 .
\]
Apply this to $A=F-F'$. At most $O(N/L^{14})$ indices lose
more than $c_3/(2\sqrt k L)$ in the distance test. This
proves \eqref{e:dist}.

\subsection{Proof of Lemma~\ref{l:frame}}
Let $F,k$ be as in the preceding claim and write
$z_i=T_i(F)\epsilon_i$. If the maximum in \eqref{e:frame}
were less than $N/L^5$, there would be a decomposition
\begin{equation}\label{e:dual}
 z=a+B^* W,\qquad
 \sum_{i,j}|a_{ij}|\le N/L^5,\quad
 \|W\|_*\le\sqrt N/L^5 .
\end{equation}
Here $B^*$ is the adjoint for the Euclidean and Frobenius
products. Indeed the support of the compact convex set on
the right is $(N/L^5)(\max |x_{ij}|+\|B(x)\|/\sqrt N)$
at $x$. Separation would contradict the assumed bound on
rescaling $x$.

Write $b=\|W\|_*$. When $u\ge1$ we can approximate $B^*W$
by
\[
 z'=\frac b u \sum_{j=1}^u B^*(y_j w_j^\T),\qquad
 \|B^*W-z'\|_2\ll b/\sqrt u ,
\]
where $y_j$ are unit vectors from the above net and
$\|w_j\|_2=1$. For $b>0$ sample $u$ terms independently
from a singular value decomposition with probabilities
proportional to the singular values. The mean squared error
after applying $B^*$ is at most $2b^2/u$, since $B$ has
norm $\sqrt2$ into Frobenius norm. Replacing the left vectors
by net points costs $O(b t^{-8})$. For $b=0$ take zero.

Use these $y_j$ as the common dictionary list. For unit
$y,w$, the sum of absolute coefficients representing
$(B^*(y w^\T))_i$ in this dictionary is at most
\[
 s^{-1/2}\sum_h |w_{i,h}|\ \|D_{ih}V_i^\T y\|_2
 \le \sqrt2\left(\sum_h |w_{i,h}|^2\right)^{1/2},
\]
since each interval has length $s$. Thus $a_i+z'_i$
has a representation of cost $b_i$ with
$\sum_i b_i\le N/L^5+\sqrt{2N}\,b=O(N/L^5)$.
Sampling signed unit dictionary vectors in proportion to
these costs shows that its distance from some span of
$u$ vectors is at most $b_i/\sqrt u$, by the same second
moment argument. Summing these distances for $z_i$, including
the approximation of $B^*W$, gives
\[
 O\left(\frac N{\sqrt u L^5}\right)
       =O\left(\frac N{\sqrt k L^4}\right),
\]
whereas \eqref{e:dist} gives at least a constant times
$N/(\sqrt k L^2)$. When $u=0$, \eqref{e:dual} gives
$\sum_i\|z_i\|_2=O(N/L^5)$ directly, again a contradiction
since $k<L^2$. Homogeneity proves the lemma.
\qed

\section{Correcting a list of permutations}\label{s:correct}

Suppose $v\asymp t$ is divisible by four. We use $v$ labels
and $v$ ordered slots in $0,\ldots,t-1$ with the following
spacing. The same residues are present in every period of length $2J$,
in pairs at positions $2a,2a+1$.
Here $J$ is a fixed power of two, and $t$ is divisible by
$2J$. Distances use the original slot numbers.

Take $L^{C_0}\le H\le t^{1/10}$ with a sufficiently large
absolute $C_0$, and $g\in\{1,2\}$, and put
\[
 N=\lfloor tH/L^3\rfloor.
\]
An event consists of permutations with multiplicities summing
to $402g$. The usual event is a pair with $201g$ copies
of each. In a list let $M$ be the sum, with multiplicities,
of the matrices of distances of the assigned slots. For
changes we use units of $2g$. The assignment counts give
the multiplicity with which a label visits a given slot.

\begin{proposition}\label{p:correct}
There are lists of $o(tH)$ events with a reference choice.
Simultaneously for all integral $Y\in\W_v$ satisfying
\begin{equation}\label{e:size}
                  \|Y\|\le t^2 H/L^{20},
\end{equation}
one can change the list so that the change in $M/(2g)$
is $Y$ outside a fixed graph of degree $\pl$.
The multiset of slots of every label within each event,
with multiplicities, is preserved. All event assignment
counts are divisible by $201g$.
\end{proposition}

The proof gives a random choice of reference events, with
success probability $1-o(1)$. We give further information
on their distribution for use in making the assignment counts
exact. All positive multiplicities are multiples of $g$ and
at least $100$. The graph is fixed before generating the list.

\subsection{The large scales}
At each scale take the matchings and signs of
Lemma~\ref{l:frame}, independently across scales. Use the
powers of two $s$ from the largest at most $t/16$ down to
$2J$, and finally use $s=1$. The outer matching $U_i$
uses one slot in each outer quarter for each pair.
Use slots in the middle half for $V_i$, assigning two
slots at separation $s$ to each pair. For $s\ge2J$ use
blocks of length $2s$ starting at period boundaries and
pair occupied slots by translation by $s$. At $s=1$ use the
adjacent pairs. This gives more than $l=\lfloor v/32\rfloor$
pairs. Assign unused labels bijectively to the other slots.
All placements can be fixed on abstract labels before the
uniform random labeling.

Use one usual event for each $i$. The first permutation has
outer orientations $\epsilon_i$ and inner orientations
$b_i\in\{-1,1\}^l$, meaning that a positive sign puts the
first endpoint on the left. The second reverses both sets
of orientations and keeps the idle assignments. The
reference $b_i$ are independent fair signs. Each permutation
is marginally uniform. The total number of events at these
scales is $O(NL)$.

Consider the contribution relative to the average over the
$b_i$, keeping everything else fixed. Put
$u_i=U_i\epsilon_i$, let $I_{ij}$ be the half-open interval of
cuts between the two inner slots, and use \eqref{e:B}.
The contribution in the indicated units is
\begin{equation}\label{e:both}
 -\frac{201s}{2}\left\{\sum_i\sym{u_i}{V_i b_i}
             +B(b)B(b)^\T-\sum_i V_iV_i^\T\right\}.
\end{equation}
Indeed changing two orientations from agreeing to disagreeing
increases the two-permutation sum between their first endpoints
by twice the length of overlap of the two intervals, by
subtracting the four absolute differences. The sign reverses
on exchanging one endpoint. An inner interval overlaps every
outer one in length $s$, and summing over cuts counts inner
overlaps. The diagonal pair terms in $B(b)B(b)^\T$ are
exactly the subtracted sum. Interactions with idle labels
are unchanged.

Let $\alpha=L^{-7}$. Allowing $b=\alpha x$ for $x$ in
\eqref{e:frame}, the linear part of \eqref{e:both} contains
the ball in $\W_v$ of radius
\begin{equation}\label{e:longradius}
                         c Ns/L^{12}
\end{equation}
in operator norm. To see this, separate in the space
$\W_v$ with its trace inner product. In direction $F$ the
support is bounded below by a constant times
$\alpha Ns\|F\|_*/L^5$ by Lemma~\ref{l:frame}, and the
pairing with a target $E$ is at most $\|F\|_*\|E\|$.

For a prescribed linear representation choose independent
signs with the indicated means $z=\alpha x$. The expectation
of the nonlinear part has norm $O(s\alpha^2 N)$.
Indeed replace the off-diagonal products by products of
means, use $\|B(z)\|\le\alpha\sqrt N$ and bound the removed
diagonal pair terms by $2\alpha^2 N$. The fluctuation of
\eqref{e:both} has norm $O(s\sqrt{Nt})$ for some choice.
We verify this last bound, also for the reference with mean
zero. Put $b=z+\eta$. For a fixed unit vector $y$ the
linear term in the braces, tested on $y$, has centered
subgaussian parameter $O(\sqrt N)$ by \eqref{e:outer}.
In the cross term the random vector $B(\eta)^\T y$ has
all unit projections subgaussian with parameter $O(1)$,
by $\|B(\cdot)\|_{2\to F}=\sqrt2$. Its inner product with
$B(z)^\T y$ therefore has parameter $O(\sqrt N)$. Finally
\[
 y^\T B(\eta) B(\eta)^\T y
     =\sum_i s^{-1}\sum_h
               (y^\T V_i D_{ih}\eta_i)^2 .
\]
Each outer summand has bounded exponential moment at a
fixed positive parameter. Use the subgaussian projections
and Jensen with weights $\|D_{ih}V_i^\T y\|_2^2/(2s)$,
which sum to at most one over $h$. Independence over $i$
and a net give the bound with failure probability
$\exp(-\Omega(t))$. This verifies the reference estimate
simultaneously at all scales as well.

Start with the errors from replacing the references at these
scales by the averages, so the initial target has norm at
most $t^2 H/L^{20}+O(t\sqrt{Nt})$. This fits
\eqref{e:longradius} at the largest scale. Choose a linear
representation for the current residual and round as above.
The error $O(s(\sqrt{Nt}+\alpha^2 N))$ is smaller than
the radius at the next scale since the successive ratios
of $s$ are bounded and $H\ge L^{C_0}$ with $C_0$ large.
All residuals remain in $\W_v$, since assignment counts
fix row sums. At $s=1$ all inner intervals are disjoint,
so the quadratic term is zero. Round independently as before,
now using the entrywise bound $O(\sqrt{NL})$ from bounded
differences and a union bound. The remaining error is
integral. Indeed at each event the change in the unweighted
sum over the two permutations is even, since the multiset
at each label is fixed. The normalization by $2g$ therefore
gives integral changes.

\subsection{Sparse outer signs}
We next use just adjacent inner pairs and progressively
fewer outer pairs. Take $r$ a power of two, from the largest
at most $p_0 v$ down to one for a small fixed $p_0>0$.
In each of $N$ independent batches choose a uniform vector
$\sigma_i$ with $r$ signs of each kind and other entries
zero. On the complement of its support $P_i$ put
$G_{v-2r}$ with an independent uniform labeling. Orient the
edges arbitrarily, writing $\tau_e=e_a-e_b$ for edge $e=ab$.
Divide them into $O(L)$ matchings of size at most $v/32$.
Use one adjacent inner slot pair in the middle half for
each edge of a matching, and pair the outer signs in the
outer quarters. Use two usual events per matching, with
opposite reference orientations on the inner pairs in the
first permutations and the same outer signs. As before all
placements and orientations can be fixed before the uniform
random labeling. Each permutation is marginally uniform.
By disjointness of the inner intervals in \eqref{e:both}
the available changes in the two events together are
\[
   201\sum_e h_e\sym{\sigma_i}{\tau_e},
                 \qquad h_e\in\{-1,0,1\}
\]
with independent choices. We use $O(NL^2)$ events in total.

We prove that, with high probability over the outer signs,
simultaneously for $F\in\W_v$,
\begin{equation}\label{e:sparse}
 \sum_{i,e}|\sigma_i^\T F \tau_e|
    \gg \frac{N\sqrt r}{v}\sum_{a,b}|F_{ab}|.
\end{equation}
Fix a label $j$ and a vector $y$ with $y_j=0$ and
$\sum y_a=0$. Conditional on $j\notin P_i$, generate the
signs by choosing $r$ disjoint random pairs and orienting
them independently. Conditional on the pairs, the first
absolute moment of the signed sum is at least a constant
times the Euclidean norm of the differences on these pairs.
Indeed the fourth moment is at most three times the square
of the second by expansion, so apply interpolation. The
Euclidean norm is at least the sum of absolute differences
divided by $\sqrt r$. For one random pair the expected
absolute difference is at least $\|y\|_1/v$ by the zero
sum off $j$. Hence the conditional absolute moment is
$\gg(\sqrt r/v)\|y\|_1$. To compare with conditioning on $j\in P_i$, proceed as follows.
Couple by replacing a uniform signed position by $j$. The
change in the absolute moment is at most $\|y\|_1/(v-1)$.
Thus with $d_{ij}=1-2\one_{\{j\in P_i\}}$ we have
\[
  \E d_{ij}|\sigma_i\cdot y|\gg (\sqrt r/v)\|y\|_1
\]
for sufficiently small $p_0$.

Here is a uniform empirical bound for this inequality. For
fixed $j$ and $p=\lceil L^2\rceil$, the $L^p$ norm of the
supremum over $\|y\|_1\le1$ of
\[
 \sum_i\left(\E d_{ij}|\sigma_i\cdot y|
                 -d_{ij}|\sigma_i\cdot y|\right)
\]
is at most twice the $L^p$ norm of
$\|\sum_i\epsilon_i\sigma_i\|_\infty$ for independent fair
scalar signs $\epsilon_i$. Indeed replace the expectations
by independent copies using Jensen, exchange originals
and copies with probability $1/2$ independently and split
the two suprema. To remove the absolute values, condition
on $\sigma_i$ and apply contraction one sign at a time.
With other terms $A_y$ fixed, put $z_y=\sigma_i\cdot y$
and $\phi(z)=d_{ij}|z|$. The larger of the two suprema
of $A_y\pm\phi(z_y)$ and also their sum are bounded by
the corresponding quantities using $z_y$ in place of
$\phi(z_y)$. For the sum use
$\phi(z_y)-\phi(z_{y'})\le |z_y-z_{y'}|$. An increasing
convex function such as $x\mapsto(x_+)^p$ therefore has
no larger sum on the first two values.

For each coordinate the summands on the right are centered,
bounded by one and have variance $2r/v$. The Taylor series
bound for the exponential moment gives tail
$2\exp(-c\min(x^2v/(Nr),x))$ for their sum.
Integrating the tail, or integrating the Gaussian and
exponential terms separately, gives $L^p$ norm
$O(\sqrt{p N r/v}+p)$, also for the maximum since
$v^{1/p}=O(1)$. This is $o(N\sqrt r/v)$. Markov's inequality
at twice the norm and a union bound over $j$ and scales
prove the empirical lower bound.

For each $i$ use \eqref{e:exp} on $F^\T\sigma_i$ restricted
to $P_i^c$. This vector has sum zero before restriction,
so the sum of absolute deviations from the restricted mean
is at least $\sum_j d_{ij}|(F^\T\sigma_i)_j|$. Sum over
$i$ and apply the empirical bound to the columns of $F$.
This proves \eqref{e:sparse}.

By separation, using real coefficients in $[-1,1]$ gives
a radius $c N\sqrt r/v$ in maximum entry on $\W_v$.
Round independently to signs with those means. Each label
is in $O(Nr/v)$ supports simultaneously with high probability,
by the binomial tail bound just used. Thus each matrix
entry uses $O(NrL/v)$ signs since the inner graph has
degree $O(L)$. Some rounding has maximum error
$O(L\sqrt{Nr/v})$ by a union bound. Both the entrywise
error at the end of the large scales and each subsequent
error fit the next radius, by $N/v\gg L^{40}$. At the end we have an integral residual with
maximum entry at most $\sqrt H\,\pl$.

\subsection{Integer changes}
Write this residual $Y$ as $X+X^\T$ with integral $X$
having zero margins and entries at most $1+\max|Y_{ij}|$
in magnitude. Split each entry as evenly as possible.
The graph of odd entries has even degrees, so orient Euler
tours, rounding up at the tail and down at the head. Apply
Lemma~\ref{l:cube} to $X$. We obtain a sum of rectangles
on two cube edges with coefficients bounded by $\sqrt H\,\pl$.
Terms with intersecting edges can be dropped since they
affect only pairs at graph distance at most two in $G_v$.
This is the fixed exceptional graph of the proposition.

For each first edge place its labels at the two extreme slots.
Divide the possible second edges, disjoint from the first,
into $O(L)$ matchings of size at most $v/8$. Use adjacent
inner slots for each matching. Let $P$ exchange the two
extreme slots, $Q$ all inner pairs, and $Q_A$ any subset
of these pairs. From the initial permutation $f$ use the event
\[
 \begin{array}{c|cccc}
     & f&PQf&Pf&Qf\\ \hline
  \text{multiplicity}/g &101&101&100&100 .
 \end{array}
\]
Apply $Q_A$ to all four permutations. The first two
contribute $101$ times the selected rectangles in our units,
and the last two $-100$ times them, by the overlap calculation
for adjacent pairs. Each label still has the same slot
multiset, with counts divisible by $201g$. Use an event
with the weights reversed as well. Repeat sufficiently
often. These events number $t\sqrt H\,\pl=o(tH)$, with
deterministic upper bounds. This proves
Proposition~\ref{p:correct}.

For later use choose the placements as follows. Complete each
inner matching by pairing off the remaining labels other than
the first edge, keeping two uniformly chosen unused labels
for the partners of the two extreme slots. Put the completed
pairs in uniform order at the remaining adjacent pairs of
slots, with independent random orientations. Only the designated
edges are switched. Use the same placement for an event and its partner with
reversed weights. Choose placements independently between
such pairs of events. This gives both signs at every edge.

\section{The dimensions}\label{s:parameters}

Fix $J=64$ and $K=8$. We need an order $t$ near $n/m$
with control of the small prime factors of $t/(4J)$.
Here is an elementary sieve estimate sufficient for this purpose.

\begin{lemma}\label{l:sieve}
For some absolute $C_1$, every interval of length $z^{C_1}$
contains an integer divisible by no prime at most $z$,
for all sufficiently large $z$.
\end{lemma}
\begin{proof}
Group the primes in $(\sqrt x,x]$ for
$x=z^{2^{-j}}$, $j=0,1,\ldots$, stopping when $x<2$.
In any group $\sum 1/p\le4$. Indeed
$\sum_{p\le x}\lfloor x/p\rfloor\log p\le\log(\lfloor x\rfloor!)$
and $\lfloor x/p\rfloor\ge x/(2p)$.

For an integer $u$ let $A_j(u)$ indicate that no prime in
group $j$ divides it. Write $E_{j,k}(u)$ for the sum of the
indicators that the product of $k$ distinct primes in that
group divides $u$, counting each set once. With $b_j=2(B+j)$
for a large fixed integer $B$, let
\[
 U_j=\sum_{k=0}^{b_j}(-1)^k E_{j,k},\qquad V_j=E_{j,b_j+1}.
\]
By the alternating binomial sums, $0\le U_j-A_j\le V_j$.
Consequently
\[
 \prod_j A_j\ge\prod_j U_j-\sum_j V_j\prod_{i\ne j}U_i .
\]
In the expression on the right replace each divisibility
indicator for $d$ by $1/d$. This evaluation factors across
groups and equals expectation under independent events with
probabilities $1/p$. The value of $U_j$ is then at least
$\prod(1-1/p)\ge e^{-8}$, and that of $V_j$ is at most
$4^{b_j+1}/(b_j+1)!$. Choose $B$ so that the sum over $j$
of the latter bounds times $e^8$ is less than $1/2$.
The whole expression after replacement is at least
$(\log z)^{-C_2}$ for an absolute $C_2$ since there are
$O(\log\log z)$ groups.

All divisors that occur are at most
$z^{\sum_j (b_j+1)2^{-j}}=z^{O(1)}$, and each occurs at
most once per product by unique factorization.
On summing over an interval, the error in replacing the
count of multiples by the interval length divided by $d$
is at most two per occurrence. The total error is thus
$z^{O(1)}$. Taking $C_1$ sufficiently large proves the lemma.
\end{proof}

Choose a large fixed constant $D>800 C_1+10$. There will be
a second constant $P_0$ sufficiently large in terms of $D$.
With $g=\gcd(n,2)$ take $m$ within two of
$(\log n)^{P_0}$ of the same parity as $n$. Apply
Lemma~\ref{l:sieve} with $z=(\log n)^{800}$ to choose $q$
with
\[
 t=4Jq,\quad n=tm+r,\qquad
       (\log n)^D\le r/m\le 2(\log n)^D .
\]
Indeed the available interval of $q$ has length
$(\log n)^D/(4J)$. Now $L=\log t\sim\log n$.
Split $r$ into
\[
 h=\lceil L^{4D+2000}\rceil
\]
positive multiples $r_\ell$ of $g$ differing by at most $g$,
by rounding $r/(gh)$ up and down. Thus
$r_\ell/m\asymp L^{-3D-2000}$ and
$\gcd(r,2)=\gcd(m,2)=g$. In particular $r$ can exceed $m$.
We will have $h$ distinct labels supplying the $r_\ell$
rows of the last slot in each ordinary event.

In all uses of $\pl$ before the last count the exponent can
be taken independently of $P_0$. In particular the arguments
use $\log m\le L$ and keep powers of $m$ explicit.
We will only require that fixed positive powers of $m$
dominate finitely many specified bounds of the form $\pl$.
All these requirements are met by taking $P_0$ sufficiently
large, before taking $n$ large.

\section{Several designated positions per label}\label{s:fibers}

Give slot $k$ and label $k$ color $\lfloor k/2\rfloor\bmod J$.
There are $b=t/J=4q$ labels per color. We also use the
finer partition into fibers indexed by
$\alpha=k\bmod 4J$. Each color consists of four fibers.
Identify a position in fiber $\alpha$ by $x\in\Z/q\Z$,
with physical slot number
\begin{equation}\label{e:physical}
                 k(\alpha,x)=\alpha+4J\rho_\alpha(x),
\end{equation}
where $\rho_\alpha$ is a permutation. Use the same coordinates
for the labels. Choose distinct offsets $c_1,\ldots,c_h$
in $\Z/q\Z$. The designated slots of label $i=(\alpha,x)$ are
\[
                  \theta_\ell(i)=k(\alpha,x+c_\ell).
\]
We will specify the choices of permutations and offsets by
probability estimates.

\subsection{The stationary permutations}
Use either a single color or all colors, thus $p=4$ or
$p=4J$ fibers. Identify their indices with a power of the
additive group of the field of four elements. Take $T$ to
be multiplication by a fixed element different from zero
and one, coordinatewise. For a multiplier $a$ such that
both $a$ and $a-1$ are units modulo $q$ use the layer of
$pq$ permutations
\begin{equation}\label{e:affine}
       (\alpha,x)\longmapsto (T\alpha+\beta,a x+y)
\end{equation}
over all translations $(\beta,y)$. Each label visits each
slot once. For each $\ell$ every permutation has a unique
label assigned to its designated slot $\theta_\ell$ since
$T-\id$ and $a-1$ are invertible. Call that label the
anchor of type $\ell$. The anchors in one permutation are
distinct. Each label anchors once per type in a layer.

The comparison model for this layer keeps the assignments
of fibers fixed and uses a uniform permutation independently
between each label fiber and its assigned slot fiber in
every permutation. In particular the mean of a prefix
indicator in a fiber is its proportion in the assigned
slot fiber.

\begin{lemma}\label{l:fiber}
One can fix the $\rho_\alpha$ so that for both kinds of
layers, at every prefix of the physical slots, the following
properties hold.
\begin{enumerate}
\item For each admissible $a$ the prefix matrix centered by the
proportion in the $pq$ slots has norm $O(\sqrt t\, L)$.
\item Average uniformly over admissible $a$. The expected
matrix of inner products of the rows of the prefix matrix
differs in norm by $O(t L^{-120})$ from its expectation
in the comparison model.
\end{enumerate}
Also the offsets can be chosen so that for any two distinct
labels $i,j$,
\begin{align}
 \frac1h\sum_\ell|\theta_\ell(i)-\theta_\ell(j)|
          &= t/3+O(t L/\sqrt h),\label{e:theta}\\
 \frac1h\sum_\ell\big(t-l_\ell-
                 |\theta_\ell(i)-l_\ell|\big)
          &= t/6+O(t L/\sqrt h),\label{e:meet}
\end{align}
where $l_\ell$ is the image of $j$ in the permutation
of \eqref{e:affine} with $i$ as anchor of type $\ell$,
for every common stationary layer and every admissible $a$.
Equation~\eqref{e:meet} holds also with the expectation
over $l_\ell$ uniform in any fixed nonempty union of fibers,
using the same union for all $\ell$.
\end{lemma}

\begin{proof}
Take independent uniform permutations $\rho_\alpha$.
For the Fourier calculation write $f$ for one zero-one
prefix indicator on the group of $p q$ indices. Use unitary
Fourier coefficients, with unit vectors the characters
divided by $\sqrt{p q}$. These characters are products of
binary signs and cyclic exponentials, with orthogonality
by the geometric series. Write $f_\alpha$ for the mean in
fiber $\alpha$ and put
\[
   \nu=p^{-1}\sum_\alpha f_\alpha(1-f_\alpha).
\]
At every frequency with nonzero cyclic component,
the absolute Fourier coefficient is $O(L)$ with failure
probability $\exp(-\Omega(L^2))$ by the permutation estimate.
The same bound holds at the nonconstant frequencies with
cyclic component zero, deterministically, since the
$f_\alpha$ differ by $O(1/q)$ by interlacing.

In the translation table of $f$ the row inner product
matrix is diagonal in these characters with eigenvalues
$p q$ times the squared absolute Fourier coefficients.
Indeed the entry at two rows is the sum of the two translates'
product, and expanding $f$ gives this identity by orthogonality.
Precomposition on the rows by $(T,a)$ just changes the
frequency by the inverse transpose. Removing the constant
frequency gives the first claim simultaneously for all $a$.

For the second claim, average over $a$. On vectors constant
within each fiber the Gram matrices in the actual and
comparison layers agree because each permutation assigns
the same counts there. There is no cross term in the actual
layer by the character calculation, and none in expectation
in the comparison model. On vectors with sum zero separately
on each fiber the comparison expectation is scalar,
\[
                             p q\,\nu\, q/(q-1).
\]
In fact for a single fiber assigned to fiber $\alpha$
the second moment on its centered vectors is
$f_\alpha(1-f_\alpha)q/(q-1)$ by sampling without replacement.
Each target fiber occurs $q$ times.

Multiplication of a nonzero cyclic frequency by a uniform
unit permutes it uniformly in its orbit $\Omega$ of frequencies
with the same greatest common divisor with $q$. This follows
prime power by prime power, by lifting units to units.
Its size $d$ is at least $L^{800}-1$, since $q$ has no
prime factor at most $(\log n)^{800}$. Requiring $a-1$ to
be a unit as well removes only an $O(L^{-799})$ fraction,
by summing $1/(p'-1)$ over primes $p'\mid q$. The resulting
change in an average of squared coefficients is $O(L^{-797})$
on the event of the preceding coefficient bounds.

Fix the frequency on the first factor and such an orbit
$\Omega$ on the second. The sum of squared coefficients
on this set is
\begin{equation}\label{e:orbit}
                       d\nu+O(d L^{-120})
\end{equation}
simultaneously with high probability. We give the concentration
argument. Start with independent Bernoulli variables of means
$f_\alpha$ on the respective fibers, subtract their means,
and condition on the specified counts per fiber. The
conditioning event has probability at least $(q+1)^{-p}$,
since the mean count is an integer and a mode of each
binomial law. After conditioning this is exactly the required
random indicator minus its fiber means, which do not affect
the indicated coefficients.

Before conditioning let $X$ be the independent centered
vector and $Q$ the real part of the orthogonal projection
onto the $d$ characters. It is positive semidefinite on
real vectors, of norm at most one, trace $d$ and constant
diagonal $d/(pq)$. Thus $\E X^\T Q X=d\nu$. The diagonal
part has centered exponential moment at $\lambda$ bounded
by $\exp(C\lambda^2 d)$, since $\sum Q_{ii}^2\le d$.
The off-diagonal part has the same bound for small
$|\lambda|$ by the random subset argument for \eqref{e:sb}.
That argument for the off-diagonal terms uses only independent
centered variables bounded by one, $\|Q\|\le1$ and
$\|Q\|_F^2\le d$. A union bound on the two deviations gives
failure probability $O(\exp(-c d L^{-240}))$ in
\eqref{e:orbit}. This permits the conditioning and a union
bound over every prefix and orbit in the lemma. The second
claim now follows by averaging and using $1/q=o(L^{-120})$.

For the last assertions, first average over all $c\in\Z/q\Z$
in place of the $c_\ell$. The two images being compared in
\eqref{e:theta} have coordinates $(\alpha,x+c)$ and
$(\alpha',x'+c)$ for distinct starting indices. In
\eqref{e:meet} they are
\[
 (\alpha,x+c),\qquad
 (\alpha+T(\alpha'-\alpha),\, x+c+a(x'-x)).
\]
They are again distinct. With random $\rho$ the expectations
of the absolute differences in physical slots are
$t/3+O(1)$ by interlacing, allowing sampling without
replacement in one fiber. Each mean physical image is
$t/2+O(1)$. A transposition in one fiber changes an average
over $c$ by $O(t/q)$ since at most four terms are affected.
Revealing the permutations successively therefore bounds
all deviations by $O(tL/\sqrt q)$ with high probability,
including all choices of $a,i,j$. With an independent
uniform second image in a union of fibers the full average
has the same estimate by interlacing alone. Finally sample
$h$ distinct offsets uniformly. Each of the averages changes
from its full average by $O(tL/\sqrt h)$ simultaneously
with high probability by the permutation estimate applied
to sampling $h$ bounded terms. The number of tests is
polynomial in $t$ since the number of fibers is fixed.
This proves the lemma.
\end{proof}

\section{Lists with prescribed visits}\label{s:lists}

We now combine stationary permutations with the correction
lists. The same $h$ labels serve as anchors throughout any
one event. The changes in Proposition~\ref{p:correct} will
act on a disjoint set of labels.

\subsection{Colors and layers}
A collection of $b=t/J$ events is called a layer here.
In these layers we use total
multiplicity $402g$ per event, in units of $201g$ for the
assignment counts.

Choose any set $A$ of $K$ colors and a disjoint set $B$ of
$K$ colors. The $v=K b$ labels of $A$ are assigned to the
slots of $B$, jointly. On the remaining colors use a bijection
from $A^c$ to $B^c$ with exactly one fixed color. To make
one, fix a color outside both, then avoid the remaining
diagonal positions by Hall's theorem \cite{Hall}, since a
complete bipartite graph minus a matching has a perfect
matching when its parts have size at least two.

In the fixed color use \eqref{e:affine}, with uniform
admissible multiplier and uniform order of the translations,
one permutation throughout each event. Elsewhere outside $A$ use
one independently relabeled addition table of order $b$ per
color, also one permutation per event. Use uniform labelings
of slots and rows and uniform order of the permutations.
These choices are independent across layers. Each label of the stationary color anchors once for each
offset. No other label in the layer can be an anchor.

On $A$ use $u$ layers where $u$ is the smallest multiple
of $K!$ at least $H$. We call this a stratum. The slots
of $B$ have the spacing required for
Proposition~\ref{p:correct}. We require each active label to
visit each active slot $2u/K$ times in units of $201g$.
The other labels visit each slot in their destination color
$2u$ times in those units. We will also use strata without
Proposition~\ref{p:correct} in which $\pl$ layers are specified
as in Section~\ref{s:residue}. We give the estimates for
both cases.

\begin{lemma}\label{l:strata}
There is a choice satisfying all the assignment counts and,
when used, Proposition~\ref{p:correct}. An active change in
that proposition changes no distances involving inactive
labels. In the reference assignment let $M$ be the
$t$ by $t$ matrix of summed ordinary slot distances, including
multiplicities, and $\overline M$ the expected sum if all
assignments were uniform bijections independently within
each of the indicated maps of sets, using the comparison
model of Section~\ref{s:fibers} on the stationary color.
Then
\begin{equation}\label{e:strata}
 M-\overline M\in\W_t,\qquad
 \|M-\overline M\|\ll t^2 (H^{3/5}\pl+H L^{-120}) .
\end{equation}
For distinct labels each entry of $\overline M$ divided
by the total multiplicity is $t/3+O(1)$. It depends only on
the sets of the two labels in the stratum, distinguishing
fibers in the stationary color.
\end{lemma}

\begin{proof}
Active changes preserve each label's multiset in an event,
and the inactive positions are fixed throughout that event.
The last assertion of the lemma follows by comparing each
ordered destination set with an equally spaced grid on
$[0,t]$. Each grid point moves $O(J)$, and excluding one
slot in the same set changes the mean by $O(1)$ since
the set has order $t$ slots. Exact assignment counts imply
the row sum assertion since the row sum in one permutation
depends only on the slot of that row.

We describe the layers on $A$. Put aside
$R=\lceil H^{3/5}\rceil$ layers rounded up to a multiple of
$K/2$ for restoring counts. Among the others include the
events of Proposition~\ref{p:correct} if required. Put complete
independent batches into layers, never splitting the
two events with reversed weights or a batch of the sparse
outer signs. Fill spare event positions, and all remaining
layers, with independent uniform permutations on the active
slots, two per event. A sparse batch has $O(L)$ events, so
there is room. In the integer changes use separate layers
for each first-edge matching, matching index for the second
edge and repetition index, splitting further if necessary.
In detail, color the first edges into $O(L)$ matchings.
For each such matching take the first available second
matching for each edge, then the second, and so on.
Partition into layers of at most $b/2$ first edges and
include the two events of a pair together. Thus a label
is an outside endpoint only $O(1)$ times per layer.

Call these last layers, the $R$ layers and any separately
specified layers special. Their total number is
$O(H^{3/5})$, including the $O(\sqrt H\,\pl)$ layers for
integer changes. All other layers are ordinary. In all
ordinary layers the reference permutations on the active
sets are marginally uniform, with independence between
batches and between layers.

We check the following estimates, giving details also of
the conditions needed for separately specified layers.
\begin{enumerate}
\item Before the $R$ layers, the matrix of discrepancies
of active assignment counts from the uniform counts
$2(u-R)/K$ has entries $O(\sqrt H\,\pl)$ and norm
$O(\sqrt{t H}\,\pl)$.
\item In each layer the centered prefix matrices on $A$ have
norm at most $\sqrt t\,\pl$, using the uniform proportion
in $B$ for centering.
\end{enumerate}
For ordinary layers, a single assignment count is a sum
of independent nonnegative batch counts bounded by $O(L)$,
with total expectation $O(H)$. Its variance is $O(HL)$.
Taylor expansion as in Section~\ref{s:counts}, applied after
division by the summand bound, gives the first entrywise
estimate with failure probability $\exp(-\Omega(L^2))$.
For the operator estimate use the matrix trace bound of that
section, since each permutation matrix has norm one and
there are $O(tH)$ batches. For the second estimate use
the permutation projection bound of Section~\ref{s:counts}.
At a fixed prefix and unit label vector each centered column
has subgaussian projection of bounded parameter. The sum
of squares over a batch divided by a bound $O(L)$ on its
length has bounded exponential moment at an absolute positive
parameter, by convexity. Sum over $O(t)$ independent batches
and use a net. This gives the estimate even if the permutations
of an event are repeated according to their bounded
multiplicities.

For any special layer before the $R$ layers it suffices to
have discrepancy $O(\pl)$ entrywise and $\sqrt t\,\pl$ in
operator norm, since there are only $\sqrt H\,\pl$ such
layers. For the integer changes, each extreme slot has a
prescribed label in each permutation, with bounded total
multiplicity per label. The two idle positions next to them
have probabilities $O(1/t)$ per label. Every other position
has probability $1/v+O(t^{-2})$ for a label that is not
prescribed at an extreme, by the uniform assignment of
pairs and the $O(1/t)$ probability of being kept idle.
This bounds the mean discrepancy by $O(1)$ per cell, and by
$O(1/t)$ except in four slot columns. The latter exception
costs $O(\sqrt t)$ in norm. Independence across pairs of
events now gives the required estimates as for ordinary
layers. For a prefix projection the extreme and idle
positions cost $O(1)$ on unit vectors. Conditional on those
positions, the remaining pairs are uniformly permuted with
independent orientations. The bounded-vector permutation
estimate and the sign estimate apply, with conditional mean
after centering of magnitude $O(1)$ since only four positions
were omitted. Thus the second estimate holds as well.
In Section~\ref{s:residue} the specified layers are checked
against the same two estimates.

The discrepancy has zero row and column sums. Use
Lemma~\ref{l:repair} with $D=\sqrt H\,\pl$ to correct its
negative. That lemma uses layers of $v/2$ events, each
event being a pair with multiplicity $201g$ per permutation.
Such a layer splits into $K/2$ layers of $b$ events,
retaining the prefix bound on every restriction of the columns.
The required number is at most $\sqrt H\,\pl=o(R)$, and
the remaining places can be filled in the same format with
zero discrepancy. This gives the exact counts. The layers on
the inactive sets can be chosen independently of this repair.

It remains to check the operator estimate in
\eqref{e:strata}. In a full layer the centered prefix matrix
has norm $\sqrt t\,\pl$ at each cut. The inactive parts use
the translation estimate. Replacing centering on each set by
global centering costs $O(1)$ in norm since the proportions
differ by $O(1/t)$. With $P=P_t$, a permutation with prefix
indicators $z_h$ has distance matrix $D_f$ satisfying
\[
                    P D_f P=-2\sum_h (Pz_h)(Pz_h)^\T ,
\]
by writing the distance as a sum of separating cuts.
Therefore the contribution of one layer to $P M P$ has
norm at most $t^2\pl$. This also bounds the corresponding
uniform expectation. For instance in the uniform model,
the projection of any prefix on a unit vector after
centering has bounded second moment. We can afford the sum
of these bounds over the special layers.

In an ordinary layer the expected prefix Gram matrix
differs from the comparison model only in the block on
the stationary color. Indeed, the translations are uniformly
ordered, each image is marginally uniform in that color,
and assignments on the other sets are independent of the
stationary permutation and have the model law at each
individual permutation. By Lemma~\ref{l:fiber} the difference
in that block costs $O(t L^{-120})$ in norm at each cut.
Consequently the bias in the expected projected distance
sum costs $O(t^2 L^{-120})$ per layer.
The centered layer contributions
are independent over layers before enforcing the high
probability conditions. Truncate at the norm bound
$t^2\pl$, which costs a negligible change of expectation
since the failure probability is $\exp(-\Omega(L^2))$ and
the crude bound is $O(t^3)$. By the matrix trace bound,
their sum after subtracting expectations costs at most
$t^2\sqrt H\,\pl$ with high probability. Since the actual
difference of full matrices has zero row sums, projection
loses nothing. This proves \eqref{e:strata}. The random
estimates hold simultaneously with the correction property,
whose failure probability tends to zero.
\end{proof}

\subsection{Restoring all color counts}
For a stratum, the assignment counts agree with those given
by $u/K!$ layers for each of the $K!$ bijections from $A$
to $B$, retaining the other color assignments. Include
additional layers for all other permutations of the $J$
colors having exactly one fixed point, with the same
multiplicity $u/K!$ for each. Each of the additional
layers uses only singleton color maps, with the construction
above. We call the combined list a package. The same estimates
hold separately on the additional layers of each type with
the same comparison rule on the stationary color. Indeed there is no active
assignment discrepancy in their construction. Over the
permutations of $J$ colors with one fixed point every color
has uniform image, by conjugation symmetry and counting fixed
points. Thus a package gives the same integral count to
every label-slot entry. Each visit of a label to a designated slot occurs as an
anchor of the corresponding type. The package uses $O(H)$ layers,
with a constant depending on $J$.

In addition we may use whole layers of $t$ events on all the
labels, using \eqref{e:affine} on all the fibers, again with a
uniform admissible multiplier and random order.
Their event multiplicity can be $402g$ or $403g$.
They again have exact uniform assignment counts.
For $O(m)$ such independent layers, with $m=t^{o(1)}$
by construction, the preceding proof gives
$O(t^2(\sqrt m\,\pl+m L^{-120}))$ in norm for the difference from their
comparison expectation, with that difference in $\W_t$.

\section{Handling the remainder}

There will be $m$ rows in each bundle $i$ and $r$ additional
rows, divided into $h$ sets of sizes $r_\ell$. We use
ordinary events totaling $tm$ permutations with multiplicities.
Every label receives each ordinary slot $m$ times.
For the moment suppose each label anchors, \emph{for each}
$\ell$, in $N_1$ events of weight $402g$ and $N_2$ events
of weight $403g$, where
\begin{equation}\label{e:weights}
       402g N_1+403g N_2=m,\qquad N_1,N_2\asymp m .
\end{equation}
The anchor of type $\ell$ in an event sends $r_\ell$ of
its rows to slot $t$. The $\ell$th set of additional rows
takes the vacated places. Call the rows sent to slot $t$
selected. The same rows are selected throughout an event.

\subsection{Selection by subgroups}

\begin{lemma}\label{l:schedule}
The rows in each bundle can be partitioned in the same way
into $\pl$ subgroups of sizes $1,2,4,\ldots,2^a$, with
at least $16m/(\min_\ell r_\ell)$ subgroups of every size
listed. In the anchor events for each $\ell$ one can select
whole subgroups of total size $r_\ell$ per event, giving
each row total selected multiplicity $r_\ell$ for this
$\ell$. For each event weight separately, every subgroup
is selected in a proportion $r_\ell/m+O(1/m)$ of those events.
\end{lemma}

\begin{proof}
Let $p=\lceil16m/(\min_\ell r_\ell)\rceil+2$. Starting
at weight one, if the remaining mass in current units is
at least $3p$, take $p$ or $p+1$ subgroups of this weight
to leave an even remainder, then double the unit. Otherwise
take all remaining units. This uses $O(p\log m)$ subgroups,
keeping at least $p$ at every level.

Fix $s=r_\ell$. Each row needs event counts $b_1,b_2$ with
$402b_1+403b_2=s/g$. Choose the largest $b_1\le sN_1/m$
in its residue class modulo $403$. The corresponding $b_2$
is within $402$ of $sN_2/m$. Give the counts
$(b_1+403,b_2-402)$ to the first
$(sN_1-m b_1)/403$ rows and $(b_1,b_2)$ to the rest.
The number of increments is integral by \eqref{e:weights}
and the equation for $b_1,b_2$. These counts are feasible
for large $n$ and have totals $s N_1,s N_2$. There are at most
two different values of $s$. Cut the ordered list of rows at
the corresponding thresholds, splitting affected subgroups
at these cuts and using binary expansion for the sizes of
the resulting pieces. We lose at most two subgroups at any
level and retain a common partition of the required sizes.

Consider one of the two event weights with $N'$ events. For a given weight let
$h_0$ be the number of its subgroups, each requiring
$d_j=s N'/m+O(1)$ selections. We allocate the numbers of
selected subgroups of this weight at the events in order
from the smallest weight to the largest. Start each event
with remaining demand $s$. At a weight below the last,
choose the event counts within two of their average
$A=\sum_j d_j/N'$ and of the parity of the respective
remaining demands, keeping their total $\sum_j d_j$.
Indeed take the largest possible integers of that parity
at most $A$, then add two at the required number of events.
The parity of their total is correct since the higher weights
are even in the current units. Subtract and halve the
remaining demands. Their deviations from their new average
stay at most two by induction. At the last weight take
the remaining demands themselves. All these counts are
between zero and $h_0$ since $A\sim h_0s/m\ge16-o(1)$ and
$s/m=o(1)$.

For each weight the two sets of counts can be realized by
a zero-one matrix on subgroups and events. For completeness
the cut conditions are
\[
       \sum_{j\in S}d_j\le\sum_{q=1}^{N'}\min(|S|,a_q),
\]
where $a_q$ are the event counts. For $|S|\le A-2$ this
follows from $d_j\le N'$. For $|S|\ge A+2$ it follows
from the total. In the intermediate range the right side
is at least $N'(A-2)$ while the left is at most
$(A+2)N'(s/m+O(1/N'))$. These conditions suffice by sending
the prescribed supplies from the subgroups to the events
along unit edges. Indeed after adjoining source and sink,
minimizing the cut over the event side gives the displayed
tests. Augment by integers along residual paths. If no path
remains, the reachable vertices give a cut of the current
flow value. This proves the assertion.
\end{proof}

\subsection{Assigning the ranks}

\begin{lemma}\label{l:magic}
Suppose a position table has been specified only at the
level of slots, one slot per row on each symbol class.
A slot of width $w$ is assigned to $w$ rows on every class
and to every row with total multiplicity $w$. Suppose $w$
is sufficiently large, class sizes are at least $100$,
and all class sizes are even if $w$ is even. One can assign
the distinct ranks of that slot to obtain Latin row and
column incidences, with the mean of the ranks of each row
in each assigned class equal to the center of the slot.
\end{lemma}

\begin{proof}
Work independently in each slot, subtracting its center.
For even $w$ use opposite pairs. For odd $w$ let
$k=\lfloor(w-1)/12\rfloor$, use the triple $\{-1,0,1\}$,
the triples
\[
             \{k+i,3k+i,-4k-2i\},\qquad 1\le i\le k,
\]
and their negatives. The absolute ranges are disjoint.
The remaining ranks form opposite pairs. Denote the numbers
of pairs and triples by $P,T$. For odd $w$, $T/w\to1/6$.

Join a row to a class of size $c$ when it is assigned the
slot on that class. We need counts $x,y$ on this incidence
with $2x+3y=c$, representing the numbers of pairs and
triples. Each row needs totals $P,T$ and each class needs
$Pc,Tc$. For odd $w$, start with $y=Tc/w$ at each incident
edge. Round up or down to the nearest choices of parity
$c$ on either side, preserving all totals. Indeed after
subtracting the lower choices and dividing by two, both
margins are integral since $T,w$ are odd. The fractional
parts give a feasible flow with unit capacities, which can
be made integral by the preceding path argument. The
rounded values are within two of $Tc/w$, so all counts
are nonnegative. For even $w$ use $y=0$ throughout.

In the multigraph of pair counts, split each class into
$c$ vertices of degree $P$ by distributing the edges.
The resulting regular bipartite graph splits into $P$
perfect matchings by Hall's theorem, since degrees give
the neighbor inequality after each removal. Label these
matchings by the pairs, assigning every pair once to every
row and $c$ times to a class of size $c$. Do the same with
the triples. In each class we now have a simple $c$-regular
graph of requested ranks versus assigned rows. Its perfect
matchings give the individual symbols. All means have the
required value by the packet sums.
\end{proof}

\section{Changing the bundles}\label{s:lift}

Write $\mathcal U_i$ for the subgroups of bundle $i$ and
$\mathcal U$ for their disjoint union. Let $w_x$ be the
size of subgroup $x$. A \emph{state} is a repartition
of these subgroups into $t$ labeled bundles of total size
$m$ each. With $p_i^\pi$ the zero-one indicator of the new
bundle $i$ in state $\pi$, write
\[
 T_\pi=(p_0^\pi,\ldots,p_{t-1}^\pi),\qquad
                   F^\pi=T_\pi F T_\pi^\T .
\]
Use $p_i$ for the original indicators and call the original
state the identity. A change by $F$ in the slot distances
of the new bundles gives $F^\pi$ on the corresponding
subgroup pairs. We will only use this interpretation for
different slots, and will exclude any pairs which can meet
in a slot.

\subsection{Two matrix facts}

A real symmetric hollow matrix with integral row sums of
even total can be rounded to an integral symmetric hollow
matrix with the same row sums, changing entries by at most
one. Indeed subtract the floors of the off-diagonal entries
and vary the fractional edges along linear dependences of
the columns $e_i+e_j$ until the remaining columns are
independent. Keep all values in the unit interval. No vertex
of the remaining graph can have degree one, so each component
is a cycle by the edge count, necessarily odd. On each such
cycle the fractional entries are $1/2$. There are evenly
many cycles by the total parity. Pair them, choose one
vertex on each and change the joining entry by one.
To ensure the error bound at that entry, increase it if
currently at the lower rounding or initially integral, and
decrease it otherwise. Alternate the roundings on each odd
cycle, using the choice of the two roundings at the marked
vertex to offset the joining change.

Second, any integral $F\in\W_t$ is a sum of a bounded
number of integral matrices in $\W_t$, each supported on
at most four colors and of norm $O(\|F\|+t)$. Fix two
auxiliary colors. For each pair of other colors take all
the entries of their cross block and extend them by rectangles
$R_{ia;jb}$, where $a,b$ are images of $i,j$ by fixed
bijections to the first and second auxiliary colors,
respectively. For a block within one other color use one
bijection to the first auxiliary color for both endpoints.
For distinct endpoints the four labels remain distinct.
Each resulting matrix has norm $O(\|F\|)$, being formed
from boundedly many permuted copies of a restriction.
Subtract. What remains has entries only at the auxiliary
colors or joining them to an outside color.

For one outside color let $X$ be its remaining block into
the two auxiliary colors. Its row sums vanish. Complete this
piece to a symmetric matrix of zero row sums by placing on
the $q=2b$ auxiliary labels a hollow block with row sums
$s=-X^\T\one$. Their sum is zero, so off the diagonal
$(s_i+s_j)/(q-2)$ works, and its norm is $O(\|X\|)$ by
$\|s\|_2\le\sqrt b\|X\|$. Round by the first fact at a cost
$O(t)$ in norm. The final remainder is already supported
on the auxiliary colors. This proves the decomposition.

\subsection{A graph and local changes}

Take $G_t$ of Section~\ref{s:counts} on the original labels,
adding disjoint four-vertex cliques within each color covering
all its labels. Denote the resulting graph by $G$. It has
degree $O(L)$. We will omit all pairs of original labels at
distance at most $20$ in $G$. The paths of length $O(L)$
between all ordered pairs with edge congestion $O(t)$
from Section~\ref{s:counts} are still available.

We use the following elementary vectors on $\mathcal U$.
\begin{enumerate}
\item $p_i-p_j$ for an edge of $G$.
\item $e_x-e_y$ for subgroups of equal size in neighboring
bundles.
\item $e_x+e_y-e_z$ for distinct subgroups $x,y$ of the
same size in one bundle and $w_z=2w_x$ in a neighboring
bundle.
\end{enumerate}
Both signs are allowed. Differences as in the second or
third case within a single bundle can be implemented as
differences of two such vectors using a subgroup of the
appropriate size in a neighboring bundle. The number of
vectors touching a given bundle is at most $\pl$.

Every vector is a contrast of two original bundle indicators
or a difference of two contrasts in two states. Indeed in
the second and third cases exchange the indicated sets of
equal mass across the edge $ij$. Taking a third bundle $h$
in the clique of $i$, distinct from $i,j$, the difference
between $p_i-p_h$ before and after that exchange is the
required vector. Call the two or three labels involved the
support of the operation, including this auxiliary label.
These supports have diameter at most two in $G$.

\begin{lemma}\label{l:lift}
A fixed family of $\pl$ states, each formed by disjoint
exchanges affecting at most four colors, has the following
property. For an integral symmetric prescription of maximum
entry $D$ on any subgroup pairs whose original bundles have
distance greater than $20$ in $G$, there are integral
$F_\pi\in\W_t$ such that
\[
             \sum_\pi F_\pi^\pi
\]
agrees with the prescription there, and
\begin{equation}\label{e:lift}
       \|F_\pi\|\le t\pl(D+m^2).
\end{equation}
The family includes the identity. Each subgroup stays in
its original bundle or moves to a neighbor in $G$.
\end{lemma}

\begin{proof}
First we give two local representations. For $x\in\mathcal U_i$,
\begin{align}
 e_x&=(w_x/m)p_i+z_x,\label{e:real}\\
 e_x&=w_x e_{\alpha_i}+z'_x,\label{e:integer}
\end{align}
where $\alpha_i$ denotes a chosen unit subgroup in bundle $i$.
In \eqref{e:real}, $z_x$ is a combination of elementary vectors
near $i$ with sum of absolute coefficients at most $\pl$.
Indeed the residual on subtracting $(w_x/m)p_i$ has weighted
sum zero with weights $w_y$ and absolute sum at most $\pl$.
Process the weights upwards. At one weight collapse all
coefficients to a representative using equal-size differences.
Transfer to the next weight at half the coefficient by using
two equal-size subgroups and their difference. In detail if
$w_u=w_v=w_z/2$,
\[
        e_u-\tfrac12 e_z
           =\tfrac12(e_u-e_v)+\tfrac12(e_u+e_v-e_z).
\]
The final coefficient vanishes by the weighted sum. The
absolute mass carried to the next level has diminished by
a factor two, so the asserted cost follows. For
\eqref{e:integer} reverse the splitting, replacing one
subgroup by two of half its size at each level. This uses
integral coefficients of total magnitude $O(m\pl)$,
including final equal-size differences. These operations
use only the bundle and its clique.

Extend the prescription by zero. Consider an entry on
subgroups $x,y$ of bundles $i,j$ at distance greater than
$20$. We represent $\sym{e_x}{e_y}$ on the required pairs.
First use \eqref{e:real}. The mixed product of $z_x$ and
$p_j$ can use $p_j-p_i$ in place of $p_j$, since
$\sym{z_x}{p_i}$ has no entries on the required pairs.
Express the difference along the path from $i$ to $j$.
The same applies with the roles exchanged. For the product
$\sym{p_i}{p_j}$ use
\[
                  -(p_i-p_j)(p_i-p_j)^\T
\]
on the required pairs. Expand along the same path. Keep
cross terms as symmetric products and discard the squares
of individual steps. This gives a representation by symmetric
products of elementary vectors. In \eqref{e:integer} the
identical argument uses the differences of successive unit
subgroups along the path in place of successive bundle
differences. Expansion there is integral, without dividing
any cross term by two.

Collect the real coefficients by unordered pairs of elementary
vectors, dropping any product whose two operation supports
intersect. It is zero on the required pairs since such a
union has diameter at most four. For each elementary vector
the sum of the absolute coefficients against all the others
is at most $tD\pl$. Indeed local uses involve one endpoint
near its support, with $O(t\pl)$ choices of the other.
Path uses involve a given edge on $O(t)$ paths and
$\pl$ choices of subgroups, and each single entry costs
at most $\pl$. Round each collected coefficient to a nearest
integer. At a given subgroup pair the resulting error is
at most $\pl$ since only $\pl$ elementary vectors use
either subgroup. It is integral. Repeat with
\eqref{e:integer} on this error. The same count costs
$t m^2\pl$ per elementary vector because each of the two
factors costs at most $m\pl$. This proves the coefficient
bound required for \eqref{e:lift}.

It remains to implement the products by a fixed small family.
For two operations with disjoint supports expand the product
of the two contrasts or differences of contrasts. Each term
is the lift of a rectangle, using the specified exchanges,
if any, on the two supports. Other exchanges disjoint from
them have no effect. A family of $\pl$ states suffices to
make every one of these choices available. To see this, group
exchange operations by their two endpoint colors, allowing
the colors to coincide. For each choice of at most two such
types, mark independently each candidate operation of those
types with probability $1/(4D_0)$, where $D_0\ge1$ bounds
the number of operations meeting any one support.
We have $D_0\le\pl$. Retain only marks disjoint from all
other marks. For given disjoint supports the probability
of marking the requested exchanges and no other operation
meeting the supports is at least $c/D_0^2$. This also covers
the case of requesting no exchange on one of the supports.
Use $O(D_0^2 L)$ independent trials and a union bound
over polynomially many requests. Include the original state.
No state changes more than four colors.

Use one available state for each term. Each label participates
in at most $\pl$ possible local operations, and each product
uses boundedly many rectangles. The maximum absolute row
sum in any one $F_\pi$ is thus bounded by the right side
of \eqref{e:lift}. This bounds its norm and proves the lemma.
\end{proof}

We record a simpler consequence of the path argument for
an integral prescription just on original labels. With values
of magnitude at most $D$ one can agree on all pairs at
graph distance greater than $20$ using a single integral
$F\in\W_t$ of norm $O(tD L^2)$ in the identity state. Expand
the negative outer square of the path difference as above,
dropping all terms on intersecting edges. A label lies on $O(tL)$ paths by congestion and degree,
and each incident step pairs with $O(L)$ steps on its path.
This gives the stated absolute row sum.

\subsection{A common adjustment between colors}

We need a smaller norm for the largest common adjustment.
In this subsection use the finer colors, that is, the fibers
of Section~\ref{s:fibers}, replacing $b$ by the fiber size
$q$ in the argument below. For every pair of these colors,
including a color with itself, fix
a graph of degree $\pl$ on the corresponding pairs of labels.
They may be chosen so that any prescribed constants $c_{ij}$
of magnitude at most $D$ for unordered color pairs are
realized off these graphs, up to entrywise error one, by
an integral $F\in\W_t$ of norm
\begin{equation}\label{e:color}
                         O(tD/L^{60}+t).
\end{equation}
Here and below entries within a color are prescribed only
at distinct labels.

To prove this, number each color by $\Z/b\Z$. Between two
different colors let $P$ be the average of the cyclic permutation
matrices for $\lceil L^{130}\rceil$ sampled shifts. Within
one color take only nonzero shifts and include their inverses
with equal weight. Choose the shifts so that the norm on
centered vectors is at most $L^{-60}$. Indeed for each
nonconstant Fourier frequency the mean multiplier is zero
or $-1/(b-1)$. The bounded difference estimate on its real
and imaginary parts and a union bound suffice. Take the
support of $P$ for the graph. Use
$c_{ij}(\one\one^\T-bP)$ on a cross block and its transpose,
and $c_{ii}(\one\one^\T-\id-(b-1)P)$ on a single color.
These blocks have zero margins and the claimed bound before
rounding. Apply the first matrix fact of this section.

\section{Exchanging ranks to set the residues}\label{s:residue}

We now fix the state family of Lemma~\ref{l:lift}. Set aside
$K+1$ special slot colors. For the corrections of
Proposition~\ref{p:correct} we will always choose $B$ disjoint
from these colors as well as from $A$, possible by $J=64$.
Thus in all layers that use an exchanged state, only original
bundles can be assigned to the special slots. The exception
is the selection at an anchor, handled below.

Consider first the distances on subgroup pairs from sufficiently
far apart original labels. Given all the classes of the
ordinary events, assign the rows in each according to the
state of that stratum. Only labels in $A$ can have changed
membership and those labels have the same counts to all
slots in $B$ within the stratum. Thus even after regrouping
each row has the original assignment counts. An anchor
is always an original bundle. Perform the selections of Lemma~\ref{l:schedule}. In the
events for which label $i$ is the anchor of type $\ell$,
each of its rows gives up $r_\ell$ visits to
$\theta_\ell(i)$, receiving the same number at slot $t$.
Include $h$ last classes of sizes $r_\ell$. In class $\ell$
each original bundle $i$ uses slot $\theta_\ell(i)$
and all additional rows use slot $t$.

Each row now visits each ordinary slot $m$ times and slot $t$
exactly $r$ times. Indeed, the additional rows of type
$\ell$ visit any ordinary slot $k$ precisely in the events
with anchor $\theta_\ell^{-1}(k)$ of type $\ell$. Each
such row therefore gets $m$ visits, and every slot receives
its width in rows at every symbol. Call two original labels
simultaneous anchors if they anchor in the same event,
necessarily for different offsets.

Two subgroups from original labels at distance greater than
$20$ in $G$ that are never simultaneous anchors use distinct
slots throughout. Let $S$ denote
their sum of absolute differences of slot indices including
multiplicities, using index $t$ for the last slot.
Before any rank exchanges Lemma~\ref{l:magic} gives their
row distances as
\begin{equation}\label{e:resbase}
                        mS+r(r-m).
\end{equation}
Indeed the sign of every rank comparison is fixed on a class.
The last center is displaced by $(r-m)/2$ from the
extrapolated center and occurs $2r$ times between the two
rows. Also $S$ is divisible by $2g$. Divide the multiplicities
by $g$ and use the equal slot counts to see that the sum
of absolute differences is even. This leaves a congruence
to arrange modulo $2gm$.

\begin{lemma}\label{l:res}
Given an integer $z$, a collection of $\pl$ additional
strata in the original state and rank exchanges in these
strata give an additional term $2\Gamma_{ij}$ in
\eqref{e:resbase} for all subgroups of bundles $i,j$ with
graph distance greater than $20$ that are never simultaneous
anchors, where
\[
              \Gamma_{ij}\equiv z\pmod{gm},\qquad
                           |\Gamma_{ij}|\le m\pl .
\]
These strata use $H=m^{3/4}$ and meet the conditions of
Lemma~\ref{l:strata}. The additional term is independent of
the later changes of permutations in all other strata.
\end{lemma}

\begin{proof}
First express the constant $z$ on these pairs by rectangles
on disjoint edges of $G$, by the negative path square
argument after Lemma~\ref{l:lift}. Assign an order to the
two edges in each term. Partition the terms by the matching
of each edge in a proper coloring of $G$ and by the
endpoint colors of both, splitting matchings further into
pieces of at most $v/8$ edges. There are $\pl$ groups
of terms. In one group all endpoints lie in a union of at
most four colors. Enlarge that union to $A$ of size $K$
and choose $B$ disjoint, of the same size, containing a
special color outside $A$. All states in this construction
are the identity.

Write $z_{ef}$ for the desired integer coefficient on first
edge $e$ and second edge $f$, using fixed orientations.
Independently for every disjoint such pair choose $u_{ef}$
uniform modulo $gm$, and let $v_{ef}=u_{ef}-z_{ef}$ modulo
$gm$. Take representatives between $0$ and $gm-1$.
For a binary place of weight $a$ let $h_{ef}$ be the bit
of $u_{ef}$ minus the bit of $v_{ef}$. These differences
are centered and take values $0,1,-1$. For fixed $e$ and
one place they are independent over the disjoint-from-$e$
second edges. Use zero for intersecting pairs.
Split a weight $a>m/96$ into a bounded number of equal
powers of two $d_0\le m/96$, using identical differences for
each piece. Use $d_0=a$ for smaller weights. For each piece
use two separate strata, with gaps $d'=2d_0$ and $d'=d_0$,
respectively. In the second stratum negate all the differences
$h_{ef}$. We will produce a change equal to $2(m+d')$ times
the sum of the corresponding rectangles with those signed
coefficients in each stratum. The combined multiplier is
$2(m+2d_0)-2(m+d_0)=2d_0$. This cancels the multiple of
$m$ even when the required modulus for $\Gamma$ is $2m$.

\smallskip
\noindent\emph{One gap.}
Give each of these strata a dedicated adjacent
slot pair $k,k+1$ of a special color in $B$, with
$|k-t/2|\le\pl$. This is possible with no reuse of dedicated
slots since only $\pl$ pieces are needed and colors are
periodic. Complete the first matching to a perfect matching
of the $v$ active labels. Use one usual event of two classes
of size $201g$ per first edge, using zero requests on added
edges. These $v/2$ events fill $K/2$ layers of $b$ events.

For a first edge with oriented labels $a,b$ put $a,b$ in
slots $k,k+1$ in the first permutation and in reverse order
in the second. For every second edge $f$ disjoint from it,
put one endpoint below $k$ and the other above $k+1$, using
only active slots. If $h_{ef}=1$ put the positive endpoint
below first and above second, reversing these choices if
$h_{ef}=-1$. For a zero use a fair orientation unchanged
in both assignments. Choose the used positions on each side
by independent uniform injections and complete the idle
positions by a uniform bijection, using the same choices
in both permutations except for the indicated reversals.
There is room on either side since we use at most $v/8$
second edges. All inactive labels, including the selected
and unselected rows of all anchors, retain their positions
in the two classes.

\smallskip
\noindent\emph{Checks on the layers.}
For a fixed edge and a fixed permutation the second-edge
orientations are independent fair signs by the random mask.
The two sides have sizes $v/2+O(\pl)$. In either permutation
a noncentral label has probability $1/v+O(\pl/t^2)$
of occupying any specified noncentral active slot.
For a paired label this follows by dividing $1/2$ by
the side size. For an idle one average over the unused
slots, of which there are $\gg t$. Each label is central
once. Thus the expected assignment error in a layer is
$O(\pl/t)$ per entry except in the two central columns
where it is $O(1)$. The same holds for an incomplete group
of these events in one layer since a given label is
central at most once. Independent choices across first edges
within a stratum give discrepancy at most $\pl$ entrywise
and $\sqrt t\,\pl$ in norm by the count and trace estimates
in Lemma~\ref{l:strata}.

For the prefix estimate fix a unit vector on the labels.
We give a little more detail since the second-edge set
is prescribed. From the two sides first select the subsets
of slots to be used by the matching. Conditional on these
subsets, the labels in each pair receive their assigned
two positions with a fair orientation. Random orientations
and uniform permutations of the two subsets give subgaussian
fluctuation of bounded parameter for the projection.
So does the permutation of the remaining slots on idle
labels. The conditional mean, apart from the two fixed
positions, uses only the proportions of the prefix in
the two selected subsets and in the idle set. For $q$ paired
positions on one side, the prefix count in the subset
fluctuates with parameter $O(\sqrt q)$ by the sampling
estimate of Section~\ref{s:counts}; its coefficient in
that mean is $O(1/\sqrt q)$ by Cauchy--Schwarz, omitting
empty subsets. For the idle term the denominator is
$\gg t$. Thus the centered projection has subgaussian
fluctuation of bounded parameter, with its mean after
subtracting the uniform proportion bounded by $O(1)$
from the slot probabilities. The same net estimate as
in Lemma~\ref{l:strata} proves the prefix bound. A union
bound suffices for all pieces, including repeated masks.
Consequently the layers can be included with the margin
repairs of that lemma.

\smallskip
\noindent\emph{Availability of the ranks.}
For the two dedicated slots, every visit of a particular
original bundle from $A$ uses this entire bundle.
Indeed a special slot can receive a partial bundle only
when that slot is a designated anchor position. The corresponding
anchor label always has the slot color, which is outside $A$. For each of the two slots and
each of the two central bundles of an event, we have $m$
assigned symbols partitioned into classes, one specified
class of size $c_*=201g$. No other piece uses that dedicated
slot. We need sets of local ranks, numbered $0,\ldots,m-1$,
as in Lemma~\ref{l:magic}, for which the specified set in
each row contains some $x,x+d'$. The choice of $x$ must
be the same for the same local row in all four assignments.

To do this, use the pairs and triples in the proof of that
lemma, first setting aside $P_*=\lfloor m/100\rfloor$
four-element packets. Each consists of $x,x+d'$ above
the center and their two reflections. Choose their positive
offsets in $[2,\lfloor(m-1)/12\rfloor]$, allowing half-integer
offsets when $m$ is even. This avoids all triples. There
are at least $m/16-O(1)$ choices of the starting offset
and earlier packets exclude at most $4P_*$. Use the same
packets in all assignments.

Order the classes in intervals around a cycle of $m$
positions, starting with the specified class. To local
row $y$ give packet $j$ in the class containing
$y+\lfloor jm/P_*\rfloor$ modulo $m$, $0\le j<P_*$.
Each packet is used exactly $c$ times in a class of size
$c$, and each row gets within one of $P_* c/m$ packets
there, by counting equally spaced points. In the first class
each row gets at least one, with the choice identical for
the four assignments. Use the same triple counts as in
Lemma~\ref{l:magic} and fill with the remaining opposite
pairs. Nonnegativity follows from
$4(P_* c/m+1)+3(Tc/m+2)<c$ for large $m$ and $c\ge100$.
The margins and parity are unchanged in the count argument.
For a dedicated slot the incidence graph of that lemma
has these whole-bundle components separately, since on
them every visit of the bundle is intact and no other rows
use the slot in those classes. Use the lemma on the remaining
components.

\smallskip
\noindent\emph{Exchange.}
In every local row of each central bundle exchange the
lower slot's rank $x$ with the upper slot's rank $x+d'$
in its other class, including the appropriate slot offsets.
The increase at the lower position is $m+d'$.
The original row multiset is preserved. In each class the
two bundles together request every rank of the two slots
$c_*$ times as before since the choices agree by local row
index. No rank repeats in the request of a row in one class.
Use the final perfect matching step of Lemma~\ref{l:magic}
on these two slots together.

For any other bundle the ranks stay on known sides of
the two slots within each class. An endpoint below first
and above second gives an increase $2(m+d')$ in distance
to $a$ and the opposite change to $b$. Reversing the order
reverses the changes. A row on the same side twice has
zero change. The distance between the central bundles is
irrelevant when they constitute an edge of $G$.
For the added edges with zero requests, make \emph{no}
exchange, so they have no effect even if far apart.
This proves the rectangle formula. A label is central at
most once per piece, giving the asserted magnitude bound
on the additional term. All arguments involve only the
specified classes, independently of other changes with
the required margins.
\end{proof}

\section{Proof of Theorem~\ref{t:main}}\label{s:finish}

\subsection{Fixing the packages}
We describe the order of the choices, including how the
prescriptions fit the available radii. Use
Section~\ref{s:parameters} and choose the subgroups first.
Their sizes in Lemma~\ref{l:schedule} may depend on $N_1,N_2$.
To avoid any dependence of the number of packages on the
choice of these counts, fix $N_1,N_2$ in advance using
\eqref{e:weights}, with $403gN_2$ within $O(1)$ of $m/2$.
This is possible by taking $N_2$ in a given residue class
modulo $402$. All packages use events of weight $402g$.
Their total per label and offset will be $o(m)$, so they can be taken
out of $N_1$. Remaining events use whole layers of $t$
as at the end of Section~\ref{s:lists}.

Use the states of Lemma~\ref{l:lift}. For each state let
$C_\pi$ be the set of at most four colors affected by its
exchanges. For \emph{each} $K$-set $A$ containing
$C_\pi$, make one correction package, with $B$ avoiding
both $A$ and the special colors. Use that state only in
the active stratum. For the identity put $H=m/L^2$, and
for every other state put $H=m^{9/10}$. In the identity
there are only a bounded number of these packages.
By the two matrix facts of Section~\ref{s:lift}, we can
therefore implement for each state changes in units of
$2g$ by any integral matrix $F_\pi\in\W_t$ with
\begin{equation}\label{e:statebudget}
                     \|F_\pi\|\le t^2 H/L^{22}.
\end{equation}
Indeed split into the bounded number of matrices on at most
four colors, enlarge the union of those colors and $C_\pi$
to $A$, and add up requests going to the same package.
The norm is within \eqref{e:size}. An entry of the change
on original subgroups is the corresponding entry of
$F_\pi^\pi$, with the exceptions of
Proposition~\ref{p:correct}. Every state in the decomposition
is chosen in advance. The packages just described and
those for Lemma~\ref{l:res}, the latter completed by the
same singleton layers, use in total
\[
     O(m/L^2) + \pl(m^{9/10}+m^{3/4})=o(m)
\]
anchor events per label and offset. An entire package
gives every label the same number for each offset since
the counts at all designated slots are uniform. Complete
the two event totals by whole layers as promised.

Use the residue construction for
\[
                     z=(d-r(r-m))/2 ,
\]
an integer. Fix the following pairs of original bundles
as exceptions, in addition to all internal pairs.
\begin{enumerate}
\item Omit distances at most $20$ in $G$, and the graphs
of the common adjustments in \eqref{e:color}.
\item For every correction stratum omit pairs of original
bundles if any of their subgroups can be sent by the specified
state to an exceptional pair in that application of
Proposition~\ref{p:correct}.
\end{enumerate}
So far the degree of the union is $\pl$, since there
are $\pl$ applications, each graph has degree $\pl$, and
a subgroup moves by at most one edge of $G$. Also omit
every pair of simultaneous anchors once the layers are
chosen. This adds at most $h^2 m$ neighbors per label,
since it anchors in at most $hm$ events. This last bound
is used only at the final count. Call all remaining pairs
of distinct original labels good.

\subsection{The costs at anchors}

We explain the estimates for the changes of slot distances
coming from selections and the last $r$ symbols. First
consider the unselected ordinary assignments. For distinct
original labels $i,j$, put
\[
                 C_{ij}=\sum_{\ell=1}^h
                    r_\ell|\theta_\ell(i)-\theta_\ell(j)|.
\]
This is the contribution of the last classes. By
\eqref{e:theta} and $|r_\ell-r/h|\le g$ it satisfies
\begin{equation}\label{e:last}
           C_{ij}=rt/3+O(t m L^{-500}+th).
\end{equation}
Indeed $rL/\sqrt h\ll m L^{-500}$.

For subgroups $x,y$ in good bundles $i,j$ respectively,
the contribution from selections of $x$ at anchors $i$,
relative to the unselected ordinary assignments, has the form
\begin{equation}\label{e:anchor}
       A_{ij}+O(t m^{3/5}\pl),\qquad
       A_{ij}=rt/6+O(t m L^{-500}).
\end{equation}
Here $A_{ij}$ is common to all subgroups $x,y$ at $i,j$.
We prove this uniformity, needed for the norm budgets below.

In an event where $i$ anchors for offset $\ell$, let $l$
be the image slot of the label carrying $y$ in a particular
permutation. If $x$ is selected, the change is
$t-l-|\theta_\ell(i)-l|$. Average this expression using
the multiplicities of the event. Denote the result by
$Z_{ij\ell}$ for this layer, suppressing its dependence
on $y$. We evaluate it using unselected positions for $y$,
so it is defined even before excluding simultaneous anchors.

In an ordinary layer involving $i$ in the stationary set,
or a whole layer, $\E Z_{ij\ell}$ depends only on $i,j$
and the layer type. When $j$ is also stationary it is
in its original bundle, and the second image is precisely
the one in \eqref{e:meet}, averaged over the multiplier.
Otherwise the slot is uniform on its destination set,
independently of which event has $i$ as the designated
anchor. In particular when subgroups are exchanged the
new bundle labels are all in the joint active set with
the same destination law. Thus by \eqref{e:meet}
\[
        h^{-1}\sum_\ell \E Z_{ij\ell}
                        =t/6+O(t L/\sqrt h).
\]
These expectations are before conditioning on any high
probability estimates. For the special layers of
Lemma~\ref{l:strata} simply use $t/6$ in place of the
expectation.

Define $A_{ij}$ by summing these expected or substituted
values over the layers where $i$ is stationary, over
$\ell$, and with the event weight times $r/(hm)$ as
coefficient. For each $\ell$ the event weights there sum to
$m$. This proves the second estimate in \eqref{e:anchor}.
For each fixed $i,j,\ell,y$ and event weight, the ordinary
layer averages are independent over layers, bounded by $t$
in magnitude. Consequently their sum differs from its
expectation by $O(t\sqrt m\,\pl)$ simultaneously by bounded
differences. The special layers are at most $m^{3/5}\pl$
in number. These estimates hold together with
Section~\ref{s:lists} by a union bound over $\pl$ packages,
since the correction estimates can use failure probability
$O(t^{-3})$ per package by the proofs above.

Use Lemma~\ref{l:schedule}. For each label $i$, offset
$\ell$ and weight, randomly permute the schedule among
the corresponding events, with all permutations equally likely. For the chosen subgroup this takes
a uniform subset of fixed size, with proportion
$r_\ell/m+O(1/m)=r/(hm)+O(1/m)$. The permutation estimate
gives deviations $O(t\sqrt m\,\pl)$ simultaneously, since
event weights are bounded. Summing over $h\le\pl$ offsets,
including the $O(1/m)$ changes of proportions, gives the
first estimate in \eqref{e:anchor}. For good pairs the
two selection contributions are additive since the bundles
never anchor together. The estimates are unchanged under
all subsequent corrections because the anchors are stationary
throughout an event and the other label's multiset of slots
is preserved there. The rank exchanges are recorded separately
as $2\Gamma_{ij}$.

\subsection{Simultaneous prescriptions}
For subgroups $x,y$ of good bundles $i,j$ we seek
the following total of slot distances:
\begin{equation}\label{e:wanted}
                S^*_{xy}=(d-r(r-m)-2\Gamma_{ij})/m .
\end{equation}
It is a multiple of $2g$ by Lemma~\ref{l:res}.
Let $S^0$ be the current sum on these subgroups,
with selections and the last $r$ symbols. It too is
divisible by $2g$ by \eqref{e:resbase}.
Thus the request $(S^*_{xy}-S^0_{xy})/(2g)$ is integral.
We show that on good pairs it is the sum of three
corrections, each using just a small fraction of
\eqref{e:statebudget}. All requests below are computed
before carrying out the changes.

\smallskip
\noindent\emph{Deviations of the ordinary permutations.}
For each stratum with state $\pi$, take the unselected
matrix $M$ and model matrix $\overline M$ from
Lemma~\ref{l:strata}. Group the additional singleton layers of each package
by color map, and treat the whole layers together.
These use the identity state. The differences lie in
$\W_t$, with total norm at most
\[
        O(t^2(m^{3/5}\pl+mL^{-120}))
\]
by \eqref{e:strata} and the total number of layers.
For a fixed nonidentity state, only boundedly many strata
use it and the bound holds with $m^{9/10}$ in place of
$m$. Use the first matrix fact in
Section~\ref{s:lift} to round $(\overline M-M)/(2g)$
to an integral matrix in $\W_t$, at a cost at most $t$
in norm and one in each entry. Request this matrix
in state $\pi$. Its lift replaces the unselected contribution
by the model on good pairs up to bounded rounding error.
Indeed both labels are in distinct slots, and the
model depends only on their destination sets. In an active
stratum the state changes memberships only within its
active set, so the model on good pairs depends just on
the original fibers, by the model in Lemma~\ref{l:strata}.
Adding these requests, including the rounding over $\pl$
strata, costs $o(t^2 H/L^{22})$ at every state.

\smallskip
\noindent\emph{Common adjustments.}
Let $M^*_{ij}$ denote the sum of model entries for different
labels in the fibers of $i,j$. It equals
$tm(t/3+O(1))$. Also
\[
  \frac{d-r(r-m)}m-\frac{2rt}3= mt^2/3+O(tm)
\]
by $n=tm+r$, $|d-\mu|\le n$, and $r/m\le\pl$.
Use \eqref{e:color} with constants
\[
          \frac1{2g}\left(\frac{d-r(r-m)}m
                            -\frac{2rt}3-M^*_{ij}\right).
\]
The norm cost in the identity state is $O(t^2m/L^{60}+t)$,
with entrywise error at most one on good pairs.
Additionally for each good pair request the nearest integer
to
\[
       -\frac1{2g}\left(C_{ij}+A_{ij}+A_{ji}
                       -2rt/3+2\Gamma_{ij}/m\right).
\]
Their magnitudes are $O(t m L^{-500}+t\pl)$ by
\eqref{e:last}, \eqref{e:anchor} and Lemma~\ref{l:res}.
The simpler path construction after Lemma~\ref{l:lift}
costs $O(t^2(m L^{-498}+\pl))$ in norm. Both identity
costs are $o(t^2m/L^{24})$.

\smallskip
\noindent\emph{Individual adjustments.}
Subtract the two sets of integral requests from the desired
integral change on the good pairs. By \eqref{e:anchor}
and the entrywise rounding bounds, what remains has
magnitude at most $t m^{3/5}\pl$ in each entry.
Apply Lemma~\ref{l:lift}. At each state the additional
operator norm is at most
\[
              \pl(t^2m^{3/5}+tm^2)
                       =o(t^2m^{9/10}/L^{22}).
\]
All uses of $\pl$ in the estimates through this point
involve fixed exponents independent of $P_0$. Indeed the
numbers of local subgroups, states, offsets, graphs in
the terminal corrections, and residue pieces are bounded
using only $D$, $L$ and $\log m\le L$. The sampling and
rounding bounds in the list construction use absolute
powers of $L$. We take $P_0$ large enough for all displayed
comparisons, including $H\ge L^{C_0}$ and the margin
repairs fitting their allocated layers. The upper bounds
$H\le t^{1/10}$ hold for all sufficiently large $n$.
This completes the required decomposition.

Apply Proposition~\ref{p:correct} to the totals using
\eqref{e:statebudget}. This preserves all assignment counts. All positive class sizes, including
those of the last $h$ classes, meet the hypotheses of
Lemma~\ref{l:magic}. Carry out its assignments with the
modifications in Lemma~\ref{l:res} and invert the resulting
position table. Equations \eqref{e:resbase} and
\eqref{e:wanted} give exactly $d$ between every two rows
of good bundles.

There are at most $nr$ pairs meeting the additional rows,
at most $tm^2/2$ internal pairs and at most $tm^2(\pl+h^2m)$
pairs above the omitted graphs. This is at most
$n(\log n)^C$ for some absolute $C$ by the choices of
$m,r,h$. This proves Theorem~\ref{t:main}.
\qed

\subsection{Limitation}
Different rows of one original bundle occupy one ordinary
slot together except in layers using regrouping, selections
at their anchors or events using the individual rank exchanges.
These exceptions use $o(n)$ symbols since even all the
packages together have total length $o(n)$ and a given label
anchors only $hm$ times counting multiplicities. Thus uniformly
on such row pairs, $D\le n m+o(n^2)=o(n^2)$.
They give $I=\Omega(n^3 m)$. An attaining square at large
eligible orders would have to avoid these short distances as
well as control all the omitted inter-bundle pairs.

\section{Independent prescriptions on the bundles}\label{s:more}

The construction admits changes much larger than the difference
between the two endpoints in the equality test. We use the
following notation for an absolute row sum:
\[
                         \rho(Z)=\max_i\sum_j |Z_{ij}|.
\]

\begin{theorem}\label{t:free}
There are absolute $C,\delta>0$ such that the following holds
for every sufficiently large $n$. There exist $t,m,r$ with
$n=tm+r$, $m,r\le(\log n)^C$, and a fixed graph on the
$t$ labels of degree at most $(\log n)^C$ with this property.
Mark $t$ disjoint bundles of $m$ rows. On unordered nonedges
of distinct labels prescribe even integers $d_{ij}$ subject to
\begin{equation}\label{e:budget}
 \max_i\sum_{j:\,ij\ {\rm prescribed}} |d_{ij}-\mu|
                                                \le\delta n^2 .
\end{equation}
There is a single Latin square realizing $D(x,y)=d_{ij}$
between every two rows in the indicated bundles.
\end{theorem}

\subsection{A law for the active labels}
We need to perturb the model on the joint active assignment
$A\to B$ of Section~\ref{s:lists}. There are $v=K b$ labels
and slots in this assignment.

\begin{lemma}\label{l:law}
For an absolute $\epsilon>0$ let $Z\in\W_v$ be real with
$\rho(Z)\le\epsilon t$. There is a distribution on permutations
of the active slots such that
\begin{enumerate}
\item each image is uniform,
\item the expected distance matrix equals its uniform
expectation plus $Z$, and
\item for each prefix the centered indicator vector has
subgaussian projections with bounded parameter on all unit
vectors.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $U$ be the mean distance between two distinct slots
within the same half of the ordered active slots, averaging
the halves equally. Let $V$ be the mean across the halves.
By interlacing, $U=t/6+O(1)$ and $V=t/2+O(1)$.
Assign the labels to the two halves by balanced signs
$\sigma$, using independent uniform orders inside the halves.
If the sign law is symmetric under negation, images are
uniform. The mean distance between different labels $i,j$ is
\[
                  (U+V)/2+(U-V)\E(\sigma_i\sigma_j)/2.
\]
In the uniform balanced law the correlation is $-1/(v-1)$.
We will change the matrix of correlations by
$H'=2Z/(U-V)$ with $\rho(H')\le1/10$.

Choose a uniform perfect matching of the labels and let $W$
be its oriented incidence matrix with columns $e_i-e_j$. Put $\gamma=(v-2)/(v-3)$. Take
$Q=W^\T H' W/\gamma$ with the diagonal cleared.
Then $\rho(Q)\le2\rho(H')$ by disjointness. There is a
random matching on the column set of $W$ with inclusion
probabilities $|Q_{ab}|$ for the edges $ab$. To see this,
give each edge a subset of the unit interval of measure
$|Q_{ab}|$, disjoint from sets already used at both endpoints.
There is room in any order since the forbidden measure
is at most $2\rho(Q)\le2/5$. Select the edges containing
one uniform point. On the selected edges use fair signs
with product the sign of $Q_{ab}$, independently across
edges. Give each remaining vertex an independent fair sign.
The vector $\tau$ obtained has second moment matrix $\id+Q$.

Use $\sigma=W\tau$. The part from $W W^\T$ gives the uniform
balanced correlations after averaging. If $i,j$ are matched
the other part is zero at $ij$. Otherwise let $a,b$ be
their partners. Then the other part at $ij$ is
\[
            (H'_{ij}-H'_{ib}-H'_{aj}+H'_{ab})/\gamma .
\]
The partners are uniform distinct labels outside $i,j$.
By the row sums the two subtracted terms have conditional
mean $-H'_{ij}/(v-2)$ each, and the last term has mean
$2H'_{ij}/((v-2)(v-3))$. Since the unmatched probability
is $(v-2)/(v-1)$, the resulting change is $H'_{ij}$.

Conditional on both matchings, each unit projection of
$\sigma$ is a signed sum with squared coefficients totaling
at most four. Its conditional mean is zero. Thus the signs
have the required subgaussian bound. Given the signs, a
prefix inside one half uses a uniform subset, so its
conditional fluctuations have the same bound by the
permutation estimate. Its conditional mean after centering
is a bounded multiple of the corresponding sign projection.
Use the complementary suffix for a prefix reaching into
the second half. This proves the lemma.
\end{proof}

\subsection{Proof of Theorem~\ref{t:free}}

First ensure that the exceptional graph is fixed before
any prescriptions. The only possible additional edges from
the choice of permutations in Section~\ref{s:finish} are
pairs of simultaneous anchors. We may take all multipliers
in \eqref{e:affine} from a fixed multiset of size
$\lceil L^{300}\rceil$, using its uniform law in every
layer. Indeed sample such a multiset from the original
admissible distribution. At each prefix the eigenvalues
of the stationary Gram matrix on centered vectors, divided
by $t$, are $O(L^2)$ in the same character basis throughout,
by Lemma~\ref{l:fiber}. Each empirical mean differs from
its expectation by at most $L^{-120}$ simultaneously for
some sample, by bounded differences and a union bound over
the polynomially many tests. The constant vectors have
deterministic eigenvalue. This preserves the norm estimates
with an absolute factor. Equation~\eqref{e:meet} already
holds for all multipliers. In simultaneous anchors the fiber
is the same and the difference of their cyclic coordinates
is $(a-1)^{-1}(c_{\ell'}-c_\ell)$. We may therefore omit all
possibilities in advance at cost at most $h^2\lceil L^{300}\rceil$
in degree.

Use the same correction packages and states. For each $K$-set
of colors $A$ add a package in the identity state, with
a disjoint $B$ avoiding the special slot colors. In its active
stratum take $H=\eta m$, for an absolute $\eta>0$ sufficiently
small. The number of added packages is bounded in terms of
$J$ alone. These packages together occupy at most half the
available events of weight $402g$ at any one label and offset,
by choosing $\eta$ small in terms of the constants in
\eqref{e:weights} and in the package count. Reserve the
usual $R$ layers of Lemma~\ref{l:strata} for repairs, without
using Proposition~\ref{p:correct} in these added packages.
All other active permutations in their active strata will
be independently sampled from Lemma~\ref{l:law}, with two
per event as before. The total multiplicity of the sampled
permutations in each added active stratum is $\gg\eta t m$.

On prescribed entries set $E_{ij}=(d_{ij}-\mu)/m$.
Extend by zero elsewhere and on the diagonal. Use the
omitted four-vertex cliques of $G$ to make the row sums
zero. In each clique of size four with deficits $s_i$
and $s=\sum s_i$, add
$(s_i+s_j-s/3)/2$ to its off-diagonal entries. This gives
$E\in\W_t$ with
\[
                \rho(E)\ll\delta n^2/m\ll\delta t^2m .
\]
The real version of the color decomposition at the start of
Section~\ref{s:lift} writes $E$ as a sum of matrices in
$\W_t$ supported on $K$-sets $A$, with the same bound up
to absolute factors on each $\rho$. Indeed copying permuted
blocks preserves the bound and the completion on the auxiliary
colors uses $|s_i|\le\rho(F)$ for the current residual $F$,
with entries $O(\rho(F)/b)$. Omit rounding in this
decomposition. For each added stratum divide its assigned
matrix by its total sampled multiplicity and use the result
as $Z$ in Lemma~\ref{l:law}. The hypothesis holds after
choosing $\delta$ small enough compared with $\eta$.

This changes the sum of the model distance matrices by
exactly $E$. To be precise, use the perturbed model on
sampled events only, and the unperturbed model on the repair
layers. Uniform one-label margins leave all other model
entries unchanged. The model row sums are unchanged as well.
Estimate~\eqref{e:strata} in Lemma~\ref{l:strata} applies
without any increase in the powers of $L$. Its separate
entry estimate $t/3+O(1)$ is used only for the unperturbed
model, since a single entry of $Z$ can have order $t$. The count estimates use
uniform single images, the centered prefix estimates use
the third assertion of Lemma~\ref{l:law}, and the stationary
bias calculation uses only independence from the stationary
layer and the prescribed model for each active permutation.
The expected projected prefix square has norm $O(t)$ per
layer by the same subgaussian estimate. The anchor proof
uses only the one-label marginals and the independence
between ordinary layers. We preserve the schedule, choosing
the same $N_1,N_2$ before the construction.

In Lemma~\ref{l:res} prescribe $z_{ij}=(d_{ij}-r(r-m))/2$
on good pairs. The negative path square decomposition
allows arbitrary integral entries, so the proof is unchanged.
Take all edge types and all binary places of representatives
modulo $gm$, even for zero coefficients, fixing the package
counts independently of the prescriptions. In
\eqref{e:wanted} replace $d$ by $d_{ij}$. The term
$(d_{ij}-\mu)/m$ is supplied by the model change in the
identity state. Thus the common adjustment uses $\mu$ for
$d$ and the original unperturbed $M^*$, with the same
bounds. All remaining integral corrections and rank
assignments apply verbatim. This proves the theorem.
\qed

\begin{corollary}\label{c:regular}
For every sufficiently large $n=3k+1$ there is a Latin
square whose distance matrix agrees with $a+2\one_{ij\in E}$
on all but $O(n(\log n)^C)$ unordered pairs, where $E$
is a $k$-regular graph on the rows. One can take the cyclic
graph joining the $\lfloor k/2\rfloor$ nearest neighbors
on each side and also antipodes if $k$ is odd.
\end{corollary}
\begin{proof}
Index the rows in cyclic order, taking the bundles to be
consecutive sets of size $m$. When $k$ is odd, $n$ is even
so the antipodal matching exists. For any one bundle, all
but $O(1)$ other bundles are entirely adjacent to it or
entirely nonadjacent. Indeed a change of adjacency requires
meeting an endpoint of the indicated arcs, or the antipodes,
within $O(m)$ positions. On uniform pairs of bundles
prescribe the values of this graph. Choose arbitrary
endpoints on the other nonedges of the omitted graph.
These prescriptions meet \eqref{e:budget} for large $n$.
Besides the exceptions counted in Theorem~\ref{t:free}
this loses only $O(tm^2)$ pairs.
\end{proof}

\end{document}